\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={Deciding stability on the real line},
 pdfauthor={Jun Liu},
 pdfkeywords={Lyapunov stability, asymptotic stability, region of attraction,
 computability, analytic functions, elementary functions}}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathcal E}
\newcommand{\LS}{\mathrm{LS}}
\newcommand{\LAS}{\mathrm{LAS}}
\newcommand{\GAS}{\mathrm{GAS}}
\newcommand{\ZERO}{\mathsf{ZERO}}
\newcommand{\roa}{\mathcal A}
\newcommand{\halt}{\mathbf 0'}
\newcommand{\SC}{\mathrm{SC}}
\DeclareMathOperator{\trdeg}{trdeg}

\newcommand{\norm}[1]{\lVert#1\rVert}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{claim}{Claim}{Claims}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,leftmargin=2.1em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,leftmargin=1.6em}
\title{Deciding stability on the real line}
\author{Jun Liu}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Can we decide whether an equilibrium attracts all nearby solutions
without being able to find an interval of attraction?
We study scalar autonomous differential equations given by finite
expressions in rational constants, arithmetic, sine and exponential.
The expression is defined off the origin and extends smoothly by zero.

For these inputs, Lyapunov stability is $\Pi^0_2$-complete, local
asymptotic stability and isolation are $\Sigma^0_2$-complete, and global
asymptotic stability is $\Pi^0_1$-complete. If isolation is promised, both
local stability questions become decidable. Yet even for locally
asymptotically stable equilibria with bounded regions of attraction, no
algorithm can produce a positive inner radius.

For a sink with a bounded region of attraction and only hyperbolic
equilibria, the number of equilibria matters. With at most four,
including the origin, we can compute both endpoints. With at most
five, no algorithm always finds an inner radius, and deciding whether
the solution from $1/2$ converges to zero is $\Pi^0_1$-complete.
Both conclusions for five hold even when the Taylor series at zero
is $-x$ and the left endpoint is $-1$.

For real analytic extensions, we can decide isolation and both local
stability properties. Under local asymptotic stability we can compute
an inner radius and each finite endpoint of the region of attraction.
We can also decide whether the extension is analytic.
Global asymptotic stability remains $\Pi^0_1$-complete even for entire
fields with derivative $-1$ at zero. The upper bounds use the complex
Schanuel statement. We give the local decision procedures relative
to zero recognition for closed expressions. We have formalized the
main results in Lean~4.
\end{abstract}

\section{Stability on the line}\label{sec:intro}

Consider the scalar differential equation
\begin{equation}\label{eq:ode}
    \dot x=f(x),\qquad f(0)=0 .
\end{equation}
To check whether the origin attracts every solution, it suffices to
check that $f(x)$ points towards zero at every nonzero $x$. To check
whether it attracts all nearby solutions, we can restrict the same
test to a neighborhood of zero. Which question is easier?

For polynomials with rational coefficients both questions are
decidable by real root isolation. We allow two more operations, sine
and exponential. We also allow a formula for $f$ to be singular at
zero, provided that its value there is prescribed to be zero and
the resulting field is smooth. In this class the local question
lies strictly higher in the arithmetical hierarchy than the global
one. The difference comes from having to determine whether \emph{some}
neighborhood works.

Two examples illustrate the role of the neighborhood. Put
$\phi(x)=\exp(-1/x^2)$ for $x\ne0$ and $\phi(0)=0$. Consider the fields
\[
   -x\phi(x),\qquad -x\phi(x)\sin^2(1/x),
\]
with both values set to zero at the origin. All their derivatives
there agree. The first field attracts every initial state to zero.
The second has equilibria at $1/(k\pi)$ for every nonzero integer $k$.
Pairs of these equilibria confine nearby trajectories, so zero is
Lyapunov stable. They also prevent it from attracting any neighborhood.
With a suitable choice of sine arguments we can arrange that the
equilibria accumulate at zero precisely when a given computer program
enumerates infinitely many distinct integers.

Suppose now that we are told that zero is isolated. On each side,
$f$ has a fixed sign sufficiently close to zero. If we knew how
close, two evaluations would decide local stability. We prove that
one can decide the two signs even without this information. We also
prove that, in general, no algorithm can supply the missing radius.
This distinction persists when we know in advance that the origin is
locally asymptotically stable and its region of attraction is bounded.

How many equilibria does it take to prevent us from finding an
interval of attraction? If every equilibrium is hyperbolic, the
answer for bounded regions of attraction is five, counting the
origin. With at most four we can compute both endpoints. With at
most five we may fail to find even one inner radius, although the
field agrees with the linear sink $\dot x=-x$ to every order at zero.

\subsection{The input and the results}

Let $\E$ be the class of finite expressions built from rational
constants and the independent variable by addition, subtraction,
multiplication, division, sine and exponential, in any finite
composition. A formula is defined at a point if every operation in
it is defined there. In particular every denominator, including one
in a subexpression that cancels, must be nonzero. For \eqref{eq:ode}
we require the expression to be defined at every real $x\ne0$.
We take $f(0)=0$ and assume that the resulting function belongs to
$C^\infty(\R)$. Our analytic class imposes the additional requirement
that $f$ be real analytic at zero. Neither a power series nor a
neighborhood of regularity is part of the input.

We use LS, LAS and GAS for Lyapunov stability, local asymptotic
stability and global asymptotic stability of the origin, respectively.
We write $\roa(f)$ for its region of attraction. An \emph{inner radius}
is a rational $\delta>0$ with $(-\delta,\delta)\subseteq\roa(f)$.
\Cref{sec:phase} gives the precise definitions and our conventions for
computability. \Cref{tab:results} summarizes the results. Each
completeness assertion uses computable many-one reductions.

\begin{table}[!htbp]
\centering
\caption{Decision and computation problems for \eqref{eq:ode}.
The upper bounds use \eqref{eq:sc}.
The last three rows assume LAS. In the last two rows the region of
attraction is also promised bounded. The symbol $\halt$ denotes
the Turing degree of the halting problem.}\label{tab:results}
\medskip
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Problem & Smooth & Real analytic\\
\midrule
Isolation of zero & $\Sigma^0_2$-complete & Decidable\\
LS & $\Pi^0_2$-complete & Decidable\\
LAS & $\Sigma^0_2$-complete & Decidable\\
GAS & $\Pi^0_1$-complete & $\Pi^0_1$-complete\\
LS and LAS given isolation & Decidable & Decidable\\
\midrule
Find an inner radius & Uncomputable & Computable\\
Decide $1/2\in\roa(f)$ & $\Pi^0_1$-complete & Decidable\\
Compute both endpoints & Degree $\halt$ & Computable\\
\bottomrule
\end{tabular*}
\end{table}

The upper bounds use the complex Schanuel statement~\cite{Schanuel2026},
given as $(\SC)$ in \cref{sec:tests}. We indicate where it enters.
The local algorithms for analytic inputs and for isolated equilibria
use only a zero test for closed expressions. The reductions to this
test and all the lower bounds are independent of $(\SC)$.

There are three main steps in the proof.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Analyticity and local information.}
If $f$ is analytic at zero, either it vanishes on a neighborhood or its
first nonzero Taylor coefficient determines stability. The difficulty
is to recover this information and a radius from the input. For
example, $x\exp(1/x)\exp(-1/x)$ is analytic after extension, although
the individual exponential factors are singular. In
\cref{sec:analytic} we eliminate such singularities using a
differential-field argument. We can also recognize when the
prescribed extension is real analytic (\cref{thm:recognition}).
\item \emph{From integer witnesses to equilibria.}
In \cref{sec:encoding} we encode a computably enumerable set by the
positive roots of an entire function built from integer arithmetic
and sine. The set is empty, finite
or infinite exactly when the root set has the corresponding property.
This requires control over how far out a single integer witness can
produce roots. In \cref{sec:classification} we use the roots directly
for the global test and their reciprocals for the local tests.
\item \emph{A sign without a radius.}
In \cref{sec:tail} we prove that if $F\in\E$ is defined and nonzero
on some positive tail, its eventual sign can be computed relative to
zero recognition for closed terms. The algorithm certifies a sign
attained at arbitrarily large arguments. For nested sines, one
oscillating phase can affect the speed of the next. We use a sequence
of changes of phase variables to find recurrent sets on which the sign
can be certified. Applying the result to $f(1/t)$ and $f(-1/t)$ settles
the isolated case.
\end{enumerate}
\Cref{sec:basin} brings these arguments together. In one fixed family
of smooth fields, every region of attraction is an interval $(-R,R)$
with either $R=1$ or $R<1/3$. An approximation to $R$ with absolute
error $1/4$ would decide the halting problem. Given any inner radius
we can compute both endpoints of every bounded basin in our class.
To obtain the sharp count in \cref{thm:count}, we construct a
second family in which a halting computation produces exactly two
additional equilibria, both simple and on the same side of zero.

\subsection{Relation to earlier work}

Arnold asked for an algorithm to decide stability from polynomial
equations of motion~\cite{Arnold1976}. Da Costa and Doria
\cite{DaCostaDoria1993} studied undecidability with more general
symbolic right-hand sides. For homogeneous polynomial fields, Korda
\cite{Korda2026} proved undecidability of LS, and Shevchenko, Liu and
Liu \cite{ShevchenkoLiuLiu2026} proved completeness for the computably
enumerable sets for GAS in sufficiently large fixed dimensions and odd
degrees. In the plane, stability of homogeneous polynomial fields
leads to comparisons of real algebraic numbers~\cite{Liu2026}. We
fix the dimension at one and vary the regularity at a single point
while keeping the operations in the input unchanged.

The results of Richardson~\cite{Richardson1968} and
Laczkovich~\cite{Laczkovich2003,Laczkovich2025} on real zeros of
elementary expressions provide a direct route to scalar GAS
undecidability. Indeed, if $P(0)\ne0$, then $-xP(x)^2$ is globally
asymptotically stable at zero exactly when $P$ has no real zero.
The local questions require more information about the distribution
of zeros. We use the construction described by
Poonen~\cite[Sections 8 and 9]{Poonen2014} together with polynomial
single-fold representation~\cite{SingleFold2026}. In Appendix~\ref{sec:powers}
we give an alternative proof of the lower bounds for smooth inputs in
\cref{thm:classification,thm:roa} using the earlier representation
with powers of two due to Jones and
Matijasevi\v{c}~\cite{JonesMatijasevic1982}.
For the positive results we use Richardson's zero recognition for
elementary numbers~\cite{Richardson1997} and polynomial differential
ideals as in Boreale~\cite{Boreale2019}.

The eventual sign problem is related to algorithms for oscillatory
limits. Van der Hoeven~\cite[Theorems 8 and 9]{VanderHoeven1996}
studies functions of sines whose phases are exp-log functions.
Salvy and Shackell~\cite{SalvyShackell2010} develop expansions with
oscillating coefficients. Shackell~\cite[Section 1]{Shackell2017}
discusses restrictions on nesting trigonometric functions in such
expansions. Here the nonvanishing promise allows us to work on a
single recurrent set even when the original function tends to zero.

The distinction between a single region of attraction and the
operation of computing it from a field is important. Zhong
\cite[Section 2]{Zhong2009} studies scalar computable systems and shows,
in particular, that finitely many equilibria suffice for computability
of each individual basin. Gra\c{c}a and Zhong~\cite{GracaZhong2009}
study the planar operator and give, in higher dimension, an analytic
field with a computable hyperbolic sink and a noncomputable basin
\cite{GracaZhong2015}. Our hard bounded examples have only finitely
many equilibria apiece. The question is whether a single algorithm
works from the finite expression for each member of the family.

\section{Scalar stability and computability}\label{sec:phase}

\subsection{The phase line}

Let $x(t;x_0)$ be the maximal solution of \eqref{eq:ode} with
$x(0;x_0)=x_0$. Local Lipschitz continuity gives uniqueness. Zero is
\emph{Lyapunov stable} if, for every $\varepsilon>0$, there exists
$\delta>0$ such that $|x_0|<\delta$ implies that the solution exists for
all $t\ge0$ and $|x(t;x_0)|<\varepsilon$ for all such $t$. Define
\[
 \roa(f)=\{x_0\in\R:\ x(t;x_0)\text{ exists for all }t\ge0
                       \text{ and tends to }0\text{ as }t\to\infty\}.
\]
For a Lyapunov stable origin, local asymptotic stability means that
$\roa(f)$ contains a neighborhood of zero, and global asymptotic
stability means that $\roa(f)=\R$. An \emph{isolation radius} is a
number $\rho>0$ such that $f(x)\ne0$ whenever $0<|x|<\rho$.

\begin{lemma}\label[lemma]{lemma:phase}
Let $f$ be locally Lipschitz with $f(0)=0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item LS holds if and only if for every $\varepsilon>0$ there are
$-\varepsilon<a<0<b<\varepsilon$ with $f(a)\ge0$ and $f(b)\le0$.
\item LAS holds if and only if $xf(x)<0$ for all sufficiently small
nonzero $x$. At an isolated equilibrium LS and LAS coincide.
\item GAS holds if and only if $xf(x)<0$ for all $x\ne0$.
\item Under LAS the region of attraction is the interval
$(-R_-,R_+)$, where
\[
 R_\pm=\inf\{s>0:f(\pm s)=0\},\qquad \inf\varnothing=+\infty .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The signs in (i) make $[a,b]$ forward invariant. At a zero endpoint
this follows from uniqueness, and at the other endpoints the field
points into the interval. Compact confinement ensures forward existence.
If the condition fails on the right, $f>0$ on some $(0,\varepsilon)$.
Every solution starting in $(0,\varepsilon/2)$ reaches
$\varepsilon/2$ in finite time since $f$ has a positive minimum between
its starting point and $\varepsilon/2$. Reflection covers the other side.

For $x_0>0$ convergence to zero holds exactly when $f$ is strictly
negative on $(0,x_0]$. Any zero in this interval prevents passage,
and a positive sign throughout makes the solution increase.
With the negative sign the solution stays in $[0,x_0]$, exists for
all positive time and decreases to a limit. A positive limit would have
strictly negative velocity, a contradiction. The same argument applies
on the left. These tests give (ii)--(iv), since in the isolated case
$f$ has a constant strict sign on each punctured half-neighborhood.
\end{proof}

In particular, given a rational isolation radius $\rho$, it suffices
to determine the signs of $f(-\rho/2)$ and $f(\rho/2)$. Both values
are nonzero and can be approximated by rational intervals of arbitrarily
small length. The problem in \cref{sec:tail} is to do without $\rho$.

\subsection{Finite inputs and uniform algorithms}

Write $\N=\{0,1,\dots\}$. Encode expressions by finite strings with
rational constants written as ratios of integers. All domain,
regularity and additional hypotheses on the inputs are promises. A
decision procedure must halt and be correct on every valid input. We
put no condition on its behavior elsewhere. A classification of a
promise problem means that on the valid inputs the answers agree
with a set of the indicated class, and that all reductions used for
hardness produce valid inputs.

A computably enumerable (c.e.) set admits a membership test that
terminates with a positive answer precisely on its members. Such
sets form $\Sigma^0_1$. Their complements form $\Pi^0_1$. A set is
in $\Sigma^0_2$ if membership has the form
$\exists n\,\forall m\,P(e,n,m)$ with a computable predicate $P$,
and $\Pi^0_2$ consists of their complements. The quantified variables
here range over $\N$. A many-one reduction transforms an instance of
one decision problem by a computable map into an instance of the
other with the same answer. Completeness means membership and
hardness for every set in that class.

Let $W_e$ be the set of natural numbers enumerated by program $e$ in
a standard effective enumeration. We use the complete sets
\begin{equation}\label{eq:index}
\begin{array}{lll}
 \{e:W_e=\varnothing\} & \text{for} & \Pi^0_1,\\
 \{e:W_e\text{ is finite}\} & \text{for} & \Sigma^0_2,\\
 \{e:W_e\text{ is infinite}\} & \text{for} & \Pi^0_2 .
\end{array}
\end{equation}
For the first, a program can print a single number if a prescribed
computation halts. For the other two and for strictness of the
hierarchy see \cite[Sections 16--17]{Marks2024}.

An algorithm \emph{relative to} a decision problem can query its
answers as an oracle. We use the halting set $K$ and write $\halt$
for its Turing degree. An algorithm computing a real number must
produce, for any $p\in\N$, a rational approximation with absolute
error at most $2^{-p}$. An operation returning real numbers has degree
$\halt$ here if $K$ suffices to compute them and any procedure for
producing the required approximations can in turn be used to decide
$K$. For a task with many acceptable answers, such as producing an
inner radius, a lower bound must work for every valid answer.

All our algorithms are uniform in the indicated finite data. In
particular, the question of computing an interval from a formula
differs from asking whether the two endpoints of one given interval
are computable numbers.

\section{Three tests for elementary expressions}\label{sec:tests}

We distinguish three questions. Is a closed expression equal to zero?
Do two formulas agree on a neighborhood? Does a function vanish
somewhere on a given compact interval? Only the last test requires
recognizing zeros at implicitly specified points.

\subsection{Constants}

A \emph{closed term} has no free variable. Let $\ZERO$ be the problem
of deciding whether a defined closed term in $\E$ is zero. Nonzero
real values can be signed by successive approximation. The identities
\[
 e^{a+ib}=e^a(\cos b+i\sin b),\qquad \cos b=1-2\sin^2(b/2)
\]
reduce zero tests for closed complex expressions over $\Q(i)$
to $\ZERO$ by separating real and imaginary parts.

The transcendence statement we use is the following form of
Schanuel's conjecture~\cite{Schanuel2026}. For all
$z_1,\dots,z_m\in\C$,
\begin{equation}\tag{SC}\label{eq:sc}
 \trdeg_{\Q}\Q(z_1,\dots,z_m,e^{z_1},\dots,e^{z_m})
 \ \ge\ \dim_{\Q}\operatorname{span}_{\Q}\{z_1,\dots,z_m\}.
\end{equation}
We use its complex form because trigonometric functions occur in the
input. For general zero recognition see Richardson~\cite{Richardson1997}.
We include the argument for closed terms, as it also gives rational
linear relations.

\begin{lemma}\label[lemma]{lemma:constants}
Under \eqref{eq:sc}, $\ZERO$ is decidable. Given a finite list of
closed expressions over $\Q(i)$ with field operations and complex
exponentiation $z\mapsto e^z$, one can compute a basis for all
rational linear relations among their values.
\end{lemma}

\begin{proof}
Replace sines by complex exponentials and process the terms from the
leaves. Keep a basis $b_1,\dots,b_r$ for the rational span of the
exponential arguments already processed, chosen from those arguments.
Let $d$ be a positive common denominator for their coordinates. All
values processed so far, including the $b_j$, are available as rational
functions over $\Q(i)$ of
\[
 u_j=\exp(b_j/d),\qquad 1\le j\le r .
\]
These numbers are algebraically independent. Indeed, apply
\eqref{eq:sc} to the $b_j/d$. Adjoining these arguments to
$\Q(i,u_1,\ldots,u_r)$ adds nothing, so this field has transcendence
degree at least $r$.

For a new argument $a$, solve $a=\sum_j q_jb_j$ with unknowns
$q_j\in\Q$ by clearing denominators and equating polynomial
coefficients over $\Q(i)$. Separate real and imaginary rational
parts. If a solution exists, replace $d$ by a multiple clearing the
additional denominators. Substitute corresponding integer powers of
the new generators for the old ones. Now $\exp(a)$ is a Laurent
monomial in the generators. If there is no solution, append $a$ to
the basis and adjoin $\exp(a/d)$ as a new generator. The same
transcendence-degree calculation applies at each step. Starting with
the empty basis, this gives exact divisor tests as well as all rational
linear relations by one final coefficient comparison.
\end{proof}

\subsection{Identities}

We use \emph{germ} at a regular point to mean a function specified
up to equality in a neighborhood of that point. The next test will
also be used with several independent variables.

\begin{lemma}\label[lemma]{lemma:identity}
Relative to $\ZERO$ one can decide whether two elementary expressions
over $\Q(i)$ in several variables agree as analytic germs at a common
regular rational point. Here we allow field operations, exponential,
sine and cosine. Agreement as germs at one such point implies agreement
at every common regular point.
\end{lemma}

\begin{proof}
Introduce variables for the independent coordinates and the
intermediate values, including a reciprocal for each division and
both sine and cosine for each trigonometric argument. For each
coordinate derivative $\partial_j$, the chain rule gives a polynomial
derivation $D_j$ on the polynomial ring in these variables. For example
if $v=1/u$ then $D_jv=-v^2D_ju$. For $v=\exp(u)$ we have
$D_jv=vD_ju$. Real and imaginary parts can also be treated separately.

Let $P$ be the difference of the two outputs. Start with the generator
$P$, then at each step adjoin all $D_j$ of the current generators.
Polynomial ideal membership detects when the ideal stops growing.
This happens in finite time by the ascending chain condition. By the
product rule the final ideal is closed under all $D_j$. Its generators
are iterated derivatives of $P$, and it contains every such derivative.
Testing the generators at the initial values by $\ZERO$ therefore
decides whether all Taylor coefficients vanish. This is the
differential ideal argument for polynomial systems
\cite[Section 5]{Boreale2019}.

For the last assertion, restrict the expressions to the complex line
through the two points. Starting at a regular point, the only
exceptional parameters on the line form a closed countable set.
Indeed, retain the previous exceptional sets under composition. At
a reciprocal, the denominator is nonzero at the starting point, so
its zeros are isolated on the complement of the previous exceptional
set. This complement is connected, since two points can be joined
by two segments avoiding a countable set. New zeros can accumulate at
finite distance only in the previous exceptional set. Induction and
the one-variable identity theorem give the assertion.
\end{proof}

If regularity is guaranteed on some nonempty real open set, a rational
regular sample can be found by enumerating rational tuples and
certifying nonzero divisors by interval arithmetic. The sample need
not lie in a specified component of the real domain. In particular
we do not need to know where an eventual identity begins.

\subsection{Zeros on a compact interval}

The following test treats a zero of even multiplicity, at which a
sign change alone gives no information.

\begin{lemma}\label[lemma]{lemma:compact}
Assume \eqref{eq:sc}. Let $J$ be a closed bounded interval with rational
endpoints. Given a term $F\in\E$ defined on $J$, one can decide whether
$F$ has a zero on $J$ and whether $F$ has either prescribed strict
sign throughout $J$.
\end{lemma}

\begin{proof}
Test the endpoints by \cref{lemma:constants}. If neither is a zero,
$F$ cannot vanish identically on any subinterval, since it is analytic
on an open interval containing $J$. Search simultaneously for a proof
of absence and for a witness to existence.

If there is no zero, a finite subdivision of $J$ with interval
enclosures for $F$ excluding zero proves this fact. To see that this
search terminates in that case, use arbitrarily fine rational
subdivisions with increasing precision. There are convergent interval
enclosures for arithmetic, sine and exponential on compact intervals
of regularity, for example from Taylor estimates. Each denominator
is separated from zero on $J$. Induction on the formula gives enclosures
of uniformly vanishing width on the subdivisions. The same argument
applies to any fixed derivative of $F$.

For the other search, enumerate $k\ge0$ and rational closed
subintervals of the interior of $J$ on which $h=F^{(k)}$ has strictly
opposite endpoint signs and $h'$ is bounded away from zero. Interleave
the enclosure tests. Each successful bracket specifies a unique zero
$\alpha$ of $h$ with $h'(\alpha)\ne0$. Rational subbrackets of arbitrarily
small length with strict endpoint signs give approximations to
$\alpha$. If $F$ has a zero of order $m$, the search with $k=m-1$
includes a bracket for that zero.

It remains to decide whether $F(\alpha)=0$ for each candidate. We
give the details because $\alpha$ need not be supplied by a closed
term. Richardson's theorem~\cite[Section 2.1 and Theorem 1]{Richardson1997}
under \eqref{eq:sc} decides vanishing of a rational polynomial at an
isolated nonsingular solution of a square system consisting of
rational polynomial equations and equations $w=\exp(z)$, given
suitable isolating data.

Introduce a variable for the argument $x$ and auxiliary variables for
the intermediate values of $h$ and $F$. Use $i^2+1=0$ with the
positive imaginary choice, write sine and cosine via complex
exponentials, and use $uv=1$ for reciprocal nodes. Each new variable
has one equation. Add the equation that the output for $h$ is zero.
The auxiliary system in the new variables is triangular with nonzero
diagonal at the lifted point. Eliminating that block in the full
Jacobian leaves the derivative $h'(\alpha)\ne0$. Thus the lifted system
$G=0$ is square and nonsingular.

The bracket proves existence and supplies approximations to all
coordinates of the lifted solution. Search for a small rational box
containing it strictly in its interior on which interval evaluation
of the determinant excludes zero. To certify uniqueness as well, take
a rational complex matrix $C$ approximating the inverse Jacobian and
require $\|I-C\,DG\|<1/2$ throughout the box in an induced matrix
norm. Both requirements hold on sufficiently small boxes by
continuity. Two solutions in the box would be fixed points of the map
$z\mapsto z-CG(z)$, whose Lipschitz constant there is less than
$1/2$. These data suffice for Richardson's test with the output
coordinate of $F$ as the polynomial.

The two searches, with all candidate tests interleaved, now decide
zero existence. In the absence of zeros the sign at one endpoint
gives the sign everywhere.
\end{proof}

\section{Analytic extensions at the equilibrium}\label{sec:analytic}

If $f$ is real analytic at zero and $f(0)=0$, then either the origin is an
isolated equilibrium or $f$ vanishes in a neighborhood of zero. In the
isolated case, the first nonzero Taylor coefficient and its order
determine the two signs required by \cref{lemma:phase}. We show that one
can also compute an interval on which these signs hold.

\begin{theorem}\label{thm:analytic}
Suppose that $f(0)=0$, that $f$ is given on $\R\setminus\{0\}$ by a term
in $\E$, and that $f$ is real analytic at zero. Relative to $\ZERO$, one
can decide isolation, $\LS$ and $\LAS$ of the origin. If the germ is
nonzero, one can compute its order $k\ge1$, its leading coefficient $c$ as
a closed term, and a positive rational $\delta$ such that
\begin{equation}\label{eq:analytic-radius}
 \left|\frac{f(x)}{x^k}-c\right|<\frac{|c|}{2}
 \qquad (0<|x|\le\delta).
\end{equation}
In particular, $\delta$ is an isolation radius. If the origin is locally
asymptotically stable, its region of attraction contains
$[-\delta,\delta]$.
\end{theorem}

If every subexpression is defined at zero, we can test for the zero germ
by \cref{lemma:identity} and compute successive Taylor coefficients there.
The difficulty is that the analyticity assumption concerns the output
alone. For example, consider the identity
\[
 x\,\frac{\exp((1+\sin x)/x)}{\exp(1/x)}
 =x\exp\left(\frac{\sin x}{x}\right),\qquad x\ne0.
\]
Both exponentials on the left have essential singularities at zero.
On the right the argument of the exponential has a removable singularity.
We first show that every analytic output has a representation in which
all arguments of exponentials extend holomorphically through zero. We
then find such a representation and derive \eqref{eq:analytic-radius}.

\subsection{Eliminating singular exponentials}

We use a complex variable $z$ and write $\sin h=(e^{ih}-e^{-ih})/(2i)$.
Let $\mathcal O$ be the ring of holomorphic germs at zero and $M$ the
field of meromorphic germs there. To accommodate the intermediate
expressions, consider holomorphic functions on disks about zero with a
relatively closed countable set containing zero removed. We identify two
such functions if they agree on their common domain after shrinking the
disks.

These functions form a differential field with derivation $D=d/dz$ and
constant field $\C$. Indeed, the complement of a countable set in a disk
is path connected. Given two points in the complement, we can join them by
two line segments by choosing the intermediate point off countably many
lines. The zeros of a nonzero function are isolated in its domain and can
accumulate inside the disk only on the excluded set. Adding the zeros to
this set therefore permits reciprocation. The field contains $M$ and is
closed under exponentiation. If the real output extends analytically
through zero, it agrees with the complexification of this extension by the
identity theorem on the common domain. Hence the output belongs to
$\mathcal O$.

The following lemma characterizes algebraic dependence at each successive
exponential.

\begin{lemma}\label[lemma]{lemma:analytic-descent}
Let $Y_j=\exp(g_j)$, $1\le j\le r$, be algebraically independent over $M$.
Set $K_0=M$ and $K_j=M(Y_1,\ldots,Y_j)$, and suppose that $g_j\in K_{j-1}$
for each $j$. For $F\in K_r$, the exponential $\exp(F)$ is algebraic over
$K_r$ if and only if
\begin{equation}\label{eq:analytic-relation}
 F-\sum_{j=1}^r q_jg_j\in\mathcal O
 \quad\text{for some }q_1,\ldots,q_r\in\Q.
\end{equation}
\end{lemma}

\begin{proof}
Each $K_j$ is a differential field since $DY_j=Y_jDg_j$. Suppose that
$E=\exp(F)$ is algebraic over $K_r$, and let $P(T)=\sum_{\ell=0}^d a_\ell
T^\ell$ be its monic minimal polynomial. We have $a_0\ne0$.
Differentiating $P(E)=0$ and subtracting $d(DF)P(E)$ gives
\[
 \sum_{\ell=0}^{d-1}\bigl(Da_\ell+(\ell-d)a_\ell DF\bigr)E^\ell=0.
\]
By minimality, each coefficient vanishes. In particular, $D(dF)=Da_0/a_0$.

We next reduce this identity from $K_j$ to $K_{j-1}$. Write $A=K_{j-1}$,
$Y=Y_j$ and $g=g_j$. We claim that if $V,H\in A(Y)$, $H\ne0$, and
$DV=DH/H$, then
\begin{equation}\label{eq:analytic-descent}
 V\in A,\qquad H=bY^m,\qquad D(V-mg)=Db/b
\end{equation}
for some $b\in A\setminus\{0\}$ and $m\in\Z$. This is the exponential case
of Rosenlicht's lemma \cite[pp.~155--157]{Rosenlicht1968} applied to
$DH/H+D(-V)=0$, followed by comparison of coefficients. We give the
argument for this case using factorization in $A[Y]$ (see also
\cite[Sections~3.1 and~3.6]{Bronstein1998}).

Let $p\ne Y$ be a monic irreducible polynomial of degree $n$ in $A[Y]$.
Then $p$ does not divide $Dp$. Indeed, $DY=Y Dg$, so divisibility would
give $Dp=n(Dg)p$ by comparison of leading coefficients. Comparing constant
coefficients would then give $D(p(0)Y^{-n})=0$. Since $p(0)\ne0$ and the
constants are $\C\subset A$, this contradicts the transcendence of $Y$
over $A$.

Call a rational function regular at $p$ if its reduced denominator is
prime to $p$. Differentiation preserves regularity at $p$ by the quotient
rule. If $V$ has a pole of order $s>0$ at $p$, write $V=p^{-s}u$ with $u$
and $1/u$ regular at $p$. Then
\[
 DV=p^{-s-1}(pDu-suDp)
\]
has a pole of order $s+1$, since $Du$ is regular at $p$ and $p$ does not
divide $Dp$. On the other hand, writing $H=p^\ell v$ with $v$ and $1/v$
regular at $p$ gives $DH/H=\ell Dp/p+Dv/v$. This has at most a simple
pole, so $V$ is regular at $p$. Hence $DV$ is regular there and $\ell=0$.
Applying this argument to every $p\ne Y$ shows that $H=bY^m$ and that $V$
is a Laurent polynomial in $Y$.

Now $DV=Db/b+mDg\in A$. Since $D(aY^k)=(Da+kaDg)Y^k$, each term $aY^k$ of
$V$ with $k\ne0$ has derivative zero. Such a term would belong to $\C$,
again contradicting transcendence. This proves
\eqref{eq:analytic-descent}.

Starting with $V=dF$ and $H=a_0$, repeated application of
\eqref{eq:analytic-descent} gives
\[
 W=dF-\sum_{j=1}^r m_jg_j\in M,\qquad DW=Db/b
\]
for integers $m_j$ and some nonzero $b\in M$. The logarithmic derivative
of a meromorphic germ has at most a simple pole at zero. A pole of $W$
would give a pole of order at least two in $DW$. Thus $W\in\mathcal O$,
proving \eqref{eq:analytic-relation}.

Conversely, let $h=F-\sum_j q_jg_j\in\mathcal O$. For a common positive
denominator $N$ of the $q_j$ we have $E^N=\exp(Nh)\prod_jY_j^{Nq_j}\in
K_r$, since $\exp(Nh)\in\mathcal O$. This proves algebraicity.
\end{proof}

Let $B$ be the subfield of $M$ obtained from $\Q(i)$ and $z$ by field
operations and by adjoining $\exp(h)$ whenever the previously constructed
$h$ belongs to $\mathcal O$. In particular, a quotient in an argument of
an exponential may have a removable singularity at zero.

\begin{proposition}\label[proposition]{prop:analytic-elimination}
If the germ of an input term belongs to $M$, then it belongs to $B$.
\end{proposition}

\begin{proof}
We process the subexpressions in order, starting with the innermost ones.
We represent all values obtained so far in $B(Y_1,\ldots,Y_r)$, where the
$Y_j$ satisfy the hypotheses of \cref{lemma:analytic-descent} and $g_j\in
B(Y_1,\ldots,Y_{j-1})$. Initially $r=0$. At every step,
\begin{equation}\label{eq:analytic-intersection}
 B(Y_1,\ldots,Y_r)\cap M=B.
\end{equation}
Indeed, if $h=P(Y)/Q(Y)\in M$ with $P,Q$ polynomials over $B$ and $Q\ne0$,
algebraic independence over $M$ gives $P_\alpha=hQ_\alpha$ for every pair
of corresponding coefficients. Thus $h=P_\beta/Q_\beta$ for any $\beta$
with $Q_\beta\ne0$.

Field operations preserve the representation. At an exponential $\exp(F)$,
append $Y_{r+1}=\exp(F)$ and $g_{r+1}=F$ if $\exp(F)$ is transcendental
over $K_r$. Otherwise \cref{lemma:analytic-descent} gives $h=F-\sum_j
q_jg_j\in\mathcal O$. By \eqref{eq:analytic-intersection}, $h\in B$, so
$\exp(h)\in B$. For a common positive denominator $N$ of the $q_j$, set
$\widetilde g_j=g_j/N$ and $\widetilde Y_j=\exp(\widetilde g_j)$. Then
\[
 Y_j=\widetilde Y_j^N,\qquad
 \exp(F)=\exp(h)\prod_{j=1}^r\widetilde Y_j^{Nq_j}.
\]
The new generators are algebraically independent over $M$ since their
$N$th powers are. Each $\widetilde g_j$ is a rational function of the
preceding new generators over $B$, by substitution of these powers. Hence
the representation is preserved. Applying \eqref{eq:analytic-intersection}
to the output proves the proposition.
\end{proof}

\subsection{Computing the order and an isolation radius}

The proof of \cref{prop:analytic-elimination} treats algebraic and
transcendental exponentials separately. Under the analyticity promise we
need not decide which case applies. We enumerate expressions for elements
of $B$ and check whether one represents the input germ. For this we need
to determine which expressions are admissible in the construction of $B$.

\begin{lemma}\label[lemma]{lemma:analytic-bounds}
Relative to $\ZERO$, one can decide whether an expression over $\Q(i)$ and
$z$ using field operations and exponentiation is admissible in the
construction of $B$. For an admissible expression one can test whether its
germ is zero. For a nonzero germ one can compute $k\in\Z$ and positive
rationals $r,b,L$, with $r\le1$, such that the germ has a representative
$z^kU(z)$, where $U$ is holomorphic on a neighborhood of the closed disk
$|z|\le r$ and
\[
 b\le |U(z)|\le L\qquad (|z|\le r).
\]
One can compute each Taylor coefficient of $U$ as a closed complex
expression over $\Q(i)$.
\end{lemma}

\begin{proof}
We use the polynomial differential identity test of \cref{lemma:identity}
(see \cite[Theorem~4.5 and Section~5]{Boreale2019}) at a regular rational
point. The test applies over $\Q(i)$ by separating real and imaginary
parts. Indeed, $e^{a+ib}=e^a(\cos b+i\sin b)$ and $\cos b=1-2\sin^2(b/2)$
reduce all closed constant tests to $\ZERO$. We check a denominator for
the zero germ before taking its reciprocal. Thus each expression to be
tested is regular off a closed countable exceptional set, and a common
regular rational point can be found by search. By \cref{lemma:identity},
equality there as germs is equivalent to equality in the differential
field used above.

We compute the bounds and the Taylor coefficients recursively. Constants
and $z$ give the initial cases. Products and quotients of nonzero germs
combine the orders and unit bounds on the smaller disk. At $\exp(h)$ we
require either the zero germ or order $k\ge0$ for $h$. In the first case
the result is one. In the second case $|h|\le L$ since $r\le1$, so
$e^{-L}\le|\exp(h)|\le e^L$. The exponential has order zero, and we can
bound these two constants from below and above by positive rationals.

For a sum of two nonzero germs, first test whether the sum vanishes
identically. Otherwise, writing $k$ for the smaller order, factor the sum
as $z^k C(z)$. The function $C$ is holomorphic on a neighborhood of the
smaller closed disk of radius $r$. Since $r\le1$, we have $|C|\le L_0$
there, where $L_0$ is the sum of the two upper bounds. Use $\ZERO$ to find
the first nonzero coefficient $c_s$ of $C(z)=\sum_{j\ge0}c_jz^j$. Cauchy's
estimates give
\begin{equation}\label{eq:analytic-cauchy}
 \left|\frac{C(z)}{z^s}-c_s\right|
 \le L_0 r^{-s}\frac{\rho/r}{1-\rho/r}
 \qquad (|z|\le\rho<r),
\end{equation}
where the quotient takes its removable value at zero. Choose a rational
$0<\rho<r$ making the right-hand side smaller than half a positive
rational lower bound for $|c_s|$. This gives the required bounds for
$C(z)/z^s$ and order $k+s$ for the sum. Subtraction follows by negation.

All coefficient calculations use power series arithmetic. In particular,
division of units uses their nonzero constant coefficients, exponentiation
uses the exponential of the constant coefficient, and division by $z^s$ in
\eqref{eq:analytic-cauchy} shifts the indices by $s$. Each requested
coefficient therefore requires only finitely many operations on closed
expressions.
\end{proof}

\begin{proof}[Proof of \cref{thm:analytic}]
Enumerate the candidate expressions in \cref{lemma:analytic-bounds}. For
each admissible one test equality with the input by \cref{lemma:identity}
at a common regular rational point. The search terminates by
\cref{prop:analytic-elimination}. If the germ is zero, the origin is
nonisolated and Lyapunov stable, and it fails to be locally asymptotically
stable.

Otherwise \cref{lemma:analytic-bounds} gives $f(x)=x^kU(x)$ near zero with
$k\ge1$ since $f(0)=0$. The identity holds throughout $0<|x|\le r$ by real
analytic continuation on each side of zero, since the input is defined at
every nonzero real point. In particular $c=U(0)$ is real and nonzero.
Taking the real part of its closed expression gives a term in the original
language. Apply \eqref{eq:analytic-cauchy} to $U$ with $s=0$ and shrink
the radius to obtain \eqref{eq:analytic-radius}. The sign of $c$ can be
determined by numerical refinement.

By \eqref{eq:analytic-radius}, $f(x)$ has the sign of $cx^k$ on the
punctured interval. Hence the origin is isolated. By \cref{lemma:phase},
both $\LS$ and $\LAS$ hold exactly when $k$ is odd and $c<0$. In this case
the vector field points towards zero throughout the punctured interval, so
every solution starting in $[-\delta,\delta]$ converges to zero.
\end{proof}

The dependence on the constant test is sharp even when the variable enters
polynomially.

\begin{proposition}\label[proposition]{prop:analytic-zero}
On the inputs of \cref{thm:analytic}, each of the three decision problems
is Turing equivalent to $\ZERO$. An algorithm computing an isolation
radius or an inner radius of the region of attraction would also decide
$\ZERO$, even if the origin is promised to be locally asymptotically
stable with a bounded region of attraction.
\end{proposition}

\begin{proof}
For a defined closed real term $c$, the origin of $\dot x=cx$ is isolated
exactly when $c\ne0$. For $\dot x=x(c^2-x^2)$, both $\LS$ and $\LAS$ hold
exactly when $c=0$. For the radius problem take
\[
 f_c(x)=-x(c^2-x^2)^2(1-x^2)^2.
\]
The origin is locally asymptotically stable for every $c$, and the
equilibria at $\pm1$ bound its region of attraction. If $c\ne0$, the
equilibria at $\pm |c|$ imply $\sigma\le |c|$ for any positive isolation
radius or inner radius $\sigma$. Thus approximating $|c|$ to within
$\sigma/4$ distinguishes $c=0$ from $c\ne0$.
\end{proof}

\subsection{Recognizing analytic extensions}

We now show how to make the algebraicity decisions in
\cref{prop:analytic-elimination}. Here we use the rational linear
relations among closed complex expressions supplied by
\cref{lemma:constants}.

\begin{theorem}\label{thm:recognition}
Under \eqref{eq:sc}, given a term in $\E$ defined at every nonzero real point, one
can decide whether its extension by zero is real analytic at the origin.
\end{theorem}

\begin{proof}
At each exponential $\exp(F)$ we decide whether
\eqref{eq:analytic-relation} holds and, if so, find rational coefficients
$q_j$. With the representation in \cref{prop:analytic-elimination}, take a
common denominator to write
\[
 F-\sum_{j=1}^r q_jg_j=\frac{P(q,Y)}{Q(Y)}.
\]
Here $P$ and $Q$ are polynomials in $Y=(Y_1,\ldots,Y_r)$ with coefficients
in $B$ for each $q\in\Q^r$, and each $P_\alpha(q)$ is affine in $q$.
Choose $\beta$ with $Q_\beta\ne0$ by \cref{lemma:analytic-bounds}. By
independence over $M$, the quotient belongs to $M$ if and only if
\begin{equation}\label{eq:analytic-coefficients}
 P_\alpha(q)Q_\beta-P_\beta(q)Q_\alpha=0
\end{equation}
as germs for all indices occurring in either polynomial. In that case it
equals $P_\beta(q)/Q_\beta$. Membership in $\mathcal O$ requires in
addition that the negative Laurent coefficients of this last quotient
vanish. These give finitely many affine equations in $q$, since
\cref{lemma:analytic-bounds} bounds the pole orders of the constant and
linear terms separately.

It remains to impose the germ identities \eqref{eq:analytic-coefficients}.
Start with the negative coefficient conditions on $P_\beta(q)/Q_\beta$.
Add successively the Laurent coefficient equations for
\eqref{eq:analytic-coefficients}, starting at a common lower bound for
their powers. At each stage \cref{lemma:constants} gives the rational
affine solution space, since all coefficients are closed complex
expressions. An empty space proves infeasibility. Otherwise test
\eqref{eq:analytic-coefficients} as exact identities on an affine basis of
this space by \cref{lemma:analytic-bounds}. If all tests pass, every point
of the space is a solution by affinity. If a test fails, a subsequent
coefficient equation excludes that basis point. Thus after finitely many
further equations the dimension drops or the space becomes empty. There
can be only finitely many strict drops.

This procedure decides \eqref{eq:analytic-relation} at every step. In the
dependent case $P_\beta(q)/Q_\beta$ represents the holomorphic remainder
in $B$, so the construction continues effectively. For the final output
the same coefficient comparison, now without unknowns, decides membership
in $M$. If the output lies outside $M$, a real analytic extension is
impossible. Otherwise \cref{lemma:analytic-bounds} applied to the
coefficient ratio decides whether the germ is zero or has positive order.
These are exactly the cases of a real analytic extension with value zero.
\end{proof}

\section{Encoding finite and infinite sets by real zeros}\label{sec:encoding}

The lower bounds require a family of functions whose real zeros record
whether a computably enumerable set is empty, finite, or infinite.
Classical reductions for elementary functions encode the existence of an
integer solution by a sign change on a dense curve
\cite[Section~9.1.3]{Poonen2014}. Laczkovich showed that even the constant
$\pi$ can be omitted from the input \cite{Laczkovich2003}.
For our purpose, a dense curve presents a difficulty. It can return to a
neighborhood of a single solution at arbitrarily large arguments.
We restrict the search near each solution to a bounded interval of
arguments and show that this interval is large enough to produce a zero.

\begin{theorem}\label{thm:encoding}
Let $U\subseteq\N^2$ be a fixed computably enumerable relation and set
$U_e=\{n\in\N:(e,n)\in U\}$. There is a single expression $Q(e,t)$
formed from integer constants, $e,t$, addition, subtraction,
multiplication and sine such that $Q_e(t)=Q(e,t)$ is even and entire
in $t$ for each $e\in\N$ and has the following properties on $\R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $U_e$ is empty, then $Q_e(t)>t^2$ for every $t\in\R$.
\item If $U_e$ is finite, then $Q_e$ has only finitely many real zeros.
\item For every $n\in U_e$, there is a zero $r$ of $Q_e$ with
      $r\ge\pi\max\{1,n\}$.
\end{enumerate}
For every $j\in\N$ there are constants $C_j>0$ and $d_j\in\N$
such that for all $e\in\N$ and $t\in\R$,
\begin{equation}\label{eq:encoding-derivatives}
  |Q_e^{(j)}(t)|\le C_j(1+e+|t|)^{d_j}.
\end{equation}
\end{theorem}

In particular, $U_e$ is infinite if and only if $Q_e$ has arbitrarily
large positive zeros. The stronger inequality in (i) will allow us
to use the same expression for the entire fields in \cref{thm:entire}.

We first give a quantitative estimate for the curve used by
Denef and Lipshitz, as described in
\cite[Section~9.1.3]{Poonen2014}.

\begin{lemma}\label[lemma]{lem:encoding-curve}
For $m\ge1$, let $h:\R\to\R^m$ have coordinates
$h_i(t)=t\sin(t^{2i-1})$, $1\le i\le m$.
There is a constant $C$ depending only on $m$ such that for every
$X_*\in\R^m$ and $T\ge2\|X_*\|_\infty+1$, some $t\in[T,T+C]$ satisfies
\[
  \|h(t)-X_*\|_\infty\le C/T .
\]
\end{lemma}

\begin{proof}
Starting at $t_0=T$, choose $t_i\ge t_{i-1}$ so that
$h_i(t_i)=(X_*)_i$. Advancing the phase $t^{2i-1}$ by at most $2\pi$
suffices, since the two sine extrema give values on opposite sides of
the target. The phase derivative is at least $T^{2i-2}$, so
$t_i-t_{i-1}\le2\pi T^{2-2i}$. In particular $t_m\le T+2\pi m$ and
$t_m-t_i\le 2\pi m T^{-2i}$. On $[t_i,t_m]$ we have
$|h_i'(t)|\le 1+(2i-1)(T+2\pi m)^{2i-1}$.
Thus $|h_i(t_m)-h_i(t_i)|\le C/T$ for every $i$, with a common $C$
that we may take at least $2\pi m$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:encoding}]
\emph{Integer witnesses.}
By the polynomial single-fold representation theorem
\cite[Theorem~1.1]{SingleFold2026}, there is an integer polynomial
$p(e,n,w)$ such that for each $e,n\in\N$ the equation $p(e,n,w)=0$
has exactly one solution $w\in\N^s$ if $n\in U_e$ and none otherwise.
The argument also works if each accepted pair has a finite nonempty
set of witnesses.

Keep $n$ and the entries of $w$ as coordinates and equate each
to a sum of four squares of new integer variables. Every natural
number has at least one and only finitely many such representations.
Writing $k\in\Z^\ell$ for the full tuple, with $k_1=n$, we obtain
a fixed system of polynomial equations
\begin{equation}\label{eq:encoding-witness}
  p_\nu(e,k)=0\qquad (1\le\nu\le N).
\end{equation}
Its solutions project onto $U_e$ in the first coordinate, with finite
fibers. We call these solutions witnesses. Since $U$ is fixed, so
are all the polynomials. Only the substitution of $e$ into the final
expression needs to be effective.

\emph{A function small only near witnesses.}
Use coordinates $X=(z,y)\in\R^m$, where $y\in\R^\ell$ and $m=\ell+1$.
We want the function to be small near $(\pi,\pi k)$ without using
$\pi$ in the formula. Choose $d\ge1$ at least the degree in $k$ of
every $p_\nu$ and expand $P_{\nu,e}(z,y)=z^d p_\nu(e,y/z)$ as a
polynomial. Define
\begin{equation}\label{eq:encoding-penalty}
\begin{aligned}
  J_e(X)&=\sin^2 z+\sum_{i=1}^{\ell}\sin^2 y_i
              +\sum_{\nu=1}^N P_{\nu,e}(z,y)^2,\\
  H_e(X)&=(z-3)^2+B_e(X)^2J_e(X).
\end{aligned}
\end{equation}
Here $B_e$ is a positive polynomial with integer coefficients to be
chosen below. At $X_*=(\pi,\pi k)$ for any witness $k$, we have
$J_e(X_*)=0$ and $H_e(X_*)=(\pi-3)^2<1/4$.

To prove the converse estimate, take a nonnegative integer-coefficient
polynomial $M_e(X)$ bounding $\|\nabla P_{\nu,e}\|_1$ for every $\nu$
throughout the unit box in the sup norm about $X$. One may add the
absolute monomial bounds for all partial derivatives, replacing each
coordinate magnitude by $2+X_i^2$ and the parameter by $1+e^2$.
Set
\[
  B=B_e(X)=4(1+M_e(X)).
\]
Suppose $H_e(X)\le1$. Then $2\le z\le4$ and
$J_e(X)\le 1/B^2$. Thus every residual in the sum of squares defining
$J_e$ has magnitude at most $1/B$.
Since $\arcsin u\le2u$ for $0\le u\le1/2$, rounding $z,y_i$
to the nearest multiples of $\pi$ gives
\[
  |z-\pi|\le2/B,\qquad \|y-\pi k\|_\infty\le2/B
  \quad\text{for some }k\in\Z^\ell .
\]
The gradient bound gives
\[
  \pi^d|p_\nu(e,k)|
   =|P_{\nu,e}(\pi,\pi k)|
   \le (1+2M_e(X))/B<1 .
\]
As $p_\nu(e,k)$ is an integer, it vanishes for every $\nu$. Thus
every point of $\{H_e\le1\}$ is within $2/B$ of a witness point
$X_*$. It follows that $\{H_e\le1\}$ is empty if $U_e$ is empty
and bounded if $U_e$ is finite.

\emph{Restricting the range of the curve.}
For positive integers $L,b$ to be chosen, put
\begin{equation}\label{eq:encoding-Q}
  S_e(X)=(L+e^2+\|X\|_2^2)^b,\qquad
  Q_e(t)=t^2+\bigl(H_e(h(t))-1\bigr)S_e(h(t))^2 .
\end{equation}
If $U_e$ is empty, then $H_e>1$ everywhere, so $Q_e(t)>t^2$.
A zero requires $H_e(h(t))\le1$ and $|t|\le S_e(h(t))$.
If $U_e$ is finite, $S_e$ is bounded on $\{H_e\le1\}$, so all real
zeros lie in a bounded interval. Each $h_i$ is even and entire,
so $Q_e$ is also even and entire. Taking $z=h_1(t)$, we have
$H_e(h(t))\ge9$ at every integer multiple of $\pi$. Thus $Q_e$
is positive there and has only finitely many zeros in any bounded
real interval.

\emph{A large zero for every witness.}
We choose $b,L$ uniformly in $e$ and in the witness $k$. Write
$A=1+e^2+\|X_*\|_2^2$. Since $H_e$ is a polynomial in $e$, the
coordinates of $X$ and their sines, differentiation gives constants
$C_1>0$ and $a\in\N$ such that
\begin{equation}\label{eq:encoding-gradient}
   \|\nabla H_e(X)\|_1\le C_1 A^a
   \qquad\text{if }\|X-X_*\|_\infty\le1/A.
\end{equation}
Indeed, on this box every coordinate has magnitude at most
$1+\sqrt A$ and the sines and cosines are bounded by one.

Take $b>a+2$ and let $T=S_e(X_*)/4$. Since the base of $S_e(X_*)$
is at least both $L$ and $A$, we can take $L$ large enough that
\begin{align*}
 T&\ge2\|X_*\|_\infty+1, & T+C&\le S_e(X_*)/3,\\
 C/T&\le1/A, & CC_1 A^a/T&<1/4,
\end{align*}
where $C$ is the constant in \cref{lem:encoding-curve}.
We may also require $S_e(X)\ge 3S_e(X_*)/4$ throughout the unit
sup-norm box about $X_*$. Indeed, the relative change in the base of
$S_e$ on this box is at most
\[
 \frac{2\sqrt m\,\|X_*\|_2+m}{L+e^2+\|X_*\|_2^2}
 \le \sqrt{m/L}+m/L,
\]
and $b$ is fixed.

Choose $t\in[T,T+C]$ by \cref{lem:encoding-curve}. The gradient
bound yields $H_e(h(t))<1/2$. It follows that
\[
 Q_e(t)\le \left(\frac19-\frac12\left(\frac34\right)^2\right)
 S_e(X_*)^2<0 .
\]
Since $Q_e$ is positive at the next multiple of $\pi$, it has a zero
$r\ge t\ge\|X_*\|_\infty\ge\pi\max\{1,n\}$.

Finally, $Q$ is a polynomial with integer coefficients in $e,t$,
$\sin(t^{2i-1})$ and $\sin(t\sin(t^{2i-1}))$ for $1\le i\le m$.
Adjoining the cosines of the same arguments gives a ring closed
under differentiation in $t$. All trigonometric factors are bounded
on the real line, which proves \eqref{eq:encoding-derivatives}.
\end{proof}

\section{The complexity of the stability tests}\label{sec:classification}

The same family of real zeros now gives lower bounds for three local
questions. Changing the sign of the field interchanges the roles of
finitely and infinitely many zeros.

\begin{theorem}\label{thm:classification}
For the smooth inputs of \cref{sec:intro}, isolation and LAS are
$\Sigma^0_2$-complete, LS is $\Pi^0_2$-complete, and GAS is
$\Pi^0_1$-complete. The upper bounds use \eqref{eq:sc}. All four
hardness statements hold for odd fields flat at the origin, with
one fixed formula for each problem and a single natural number
parameter.
\end{theorem}

\begin{proof}
For the upper bounds, let $m\ge n\ge1$ be integers and set
\[
 I^+_{n,m}=[1/m,1/n],\quad I^-_{n,m}=-I^+_{n,m},\quad
 D_{n,m}=I^+_{n,m}\cup I^-_{n,m}.
\]
By \cref{lemma:phase},
\begin{align*}
 0\text{ is isolated}
 &\iff \exists n\ \forall m\ge n\quad f\ne0 \text{ on }D_{n,m},\\
 \LAS
 &\iff \exists n\ \forall m\ge n\quad xf(x)<0 \text{ on }D_{n,m},\\
 \neg\LS
 &\iff \exists s\in\{+,-\}\ \exists n\ \forall m\ge n
                  \quad xf(x)>0 \text{ on } I^s_{n,m},\\
 \GAS
 &\iff \forall n\ge1\quad xf(x)<0 \text{ whenever }1/n\le |x|\le n .
\end{align*}
For example, failure of LS requires an entire punctured
half-neighborhood on which the field points strictly outwards.
\Cref{lemma:compact} decides each compact condition. The universal
tests can also be written with predicates total on all input strings.
Require for every time bound that the corresponding compact test has
not rejected within that time. On valid inputs it always terminates.
This proves the asserted upper bounds.

For hardness take $U_e=W_e$ in \cref{thm:encoding} and put
\begin{equation}\label{eq:flat-family}
 f_e^\pm(x)=\pm x\exp(-1/x^4)\,Q_e(1/x)^2\quad(x\ne0),
 \qquad f_e^\pm(0)=0 .
\end{equation}
Both fields are odd. By \eqref{eq:encoding-derivatives}, each
derivative off zero is bounded near zero by a polynomial in $1/|x|$
times $\exp(-1/x^4)$. The bound tends to zero faster than any
power of $|x|$. Successive difference quotients at zero therefore
give a smooth extension with every derivative zero. We call such a
field \emph{flat} at zero.

If $W_e$ is finite, $Q_e$ has no zeros sufficiently far out, so
$f_e^-$ points strictly inwards near zero and $f_e^+$ points strictly
outwards. If $W_e$ is infinite, take positive roots $r_j\to\infty$ of
$Q_e$. For either sign the equilibria $\pm1/r_j$ bound invariant
intervals shrinking to zero. They preclude local attraction. Finally
$Q_e$ has a positive zero exactly when $W_e$ is nonempty. It follows
that
\begin{equation}\label{eq:classification}
\begin{aligned}
 0\text{ is isolated for } f_e^\pm
       &\iff W_e\text{ is finite},\\
 \LAS\text{ holds for } f_e^-
       &\iff W_e\text{ is finite},\\
 \LS\text{ holds for } f_e^+
       &\iff W_e\text{ is infinite},\\
 \GAS\text{ holds for } f_e^-
       &\iff W_e=\varnothing .
\end{aligned}
\end{equation}
The complete sets in \eqref{eq:index} give the lower bounds.
\end{proof}

In particular the implication from GAS to LAS goes in the opposite
direction from the ordering by computational difficulty. Deciding LAS
requires choosing the neighborhood as well as testing its punctured
subintervals. No such choice occurs in the global sign test.

\subsection{Global stability of entire vector fields}

The same $Q_e$ also gives entire fields with a common local decay
estimate. Here we evaluate $Q_e$ at $x$ itself. The large zeros
therefore affect global attraction while the local behavior remains
uniform in $e$.

\begin{theorem}\label{thm:entire}
GAS is $\Pi^0_1$-complete on the analytic class, with the upper bound
using \eqref{eq:sc}. Hardness already holds for a fixed family of odd
entire fields with one natural number parameter, using only integers,
addition, subtraction, multiplication and sine. Every field in the
family satisfies $f'(0)=-1$, and all solutions starting in
$[-1/2,1/2]$ satisfy
\[
       |x(t)|\le e^{-9t/16}|x(0)| \qquad(t\ge0).
\]
\end{theorem}

\begin{proof}
The upper bound follows by restricting the smooth test in
\cref{thm:classification} to analytic inputs. For hardness use the
same $Q_e$ as in \eqref{eq:flat-family} and set
\[
  q_e(x)=1+x^2\bigl(Q_e(x)^2-1\bigr),\qquad f_e(x)=-xq_e(x)^2.
\]
Then $q_e$ is even and entire, and $q_e(0)=1$. Thus $f_e$ is odd
and entire with $f_e'(0)=-1$. Along every solution,
\[
 \frac{d}{dt}x(t)^2=-2x(t)^2q_e(x(t))^2\le0.
\]
In particular all solutions exist for all positive times. On the
invariant interval $[-1/2,1/2]$ we have $q_e(x)\ge1-x^2\ge3/4$.
The differential inequality for $x(t)^2$ gives the stated decay.

If $W_e=\varnothing$, then $q_e(x)>0$ for $|x|<1$ by the bound
$q_e(x)\ge1-x^2$. For $|x|\ge1$, \cref{thm:encoding} gives
$Q_e(x)>x^2\ge1$, so $q_e(x)>0$ there as well. Hence zero is GAS.
If $W_e\ne\varnothing$, take a root $r\ge\pi$ of $Q_e$. Then
$q_e(r)=1-r^2<0$, so $q_e$ has a zero in $(0,r)$. The corresponding
equilibrium rules out GAS. Thus GAS is equivalent to $W_e=\varnothing$.
\end{proof}

The field in this proof belongs to the polynomial ring generated by
$x$, $\sin(x^j)$ and $\sin(x\sin(x^j))$, $j\ge1$, over the integers.
For this ring all sine arguments vanish at zero, so the initial values
in the differential ideal test are rational. Isolation and both local
decisions on this subclass require no transcendence input.

\section{An isolated equilibrium without a supplied radius}\label{sec:tail}

By \cref{lemma:phase}, isolation reduces the two local stability
questions to the signs of the field on either side of the origin.
The difficulty is that we may have no way to choose a point close
enough to the origin to read off either sign.  We use the change of
variables \(x=\pm 1/t\) and prove the following result.

\begin{theorem}\label{thm:tail}
Let \(F\) be a term in \(\E\) in the variable \(t\).  Suppose that
\(F(t)\) is defined and nonzero for all sufficiently large positive
\(t\).  Relative to \(\ZERO\), there is an algorithm that determines
the eventual sign of \(F\) from the term alone.
\end{theorem}

Continuity makes the sign constant on some tail.  It therefore suffices
to certify that one strict sign occurs at arbitrarily large arguments.
The certificate need not give a threshold beyond which that sign holds.

\begin{corollary}\label[corollary]{cor:tail-local}
Suppose \(f\) is given by a term in \(\E\) on a punctured neighborhood
of zero, the extension by \(f(0)=0\) is locally Lipschitz, and zero is
an isolated equilibrium of \(\dot x=f(x)\).  Then \(\LS\) and \(\LAS\)
coincide.  Without a supplied isolation radius, each decision problem
on this promise is Turing equivalent to \(\ZERO\).  The equivalence
persists for smooth fields flat at zero and analytic everywhere else.
\end{corollary}

\begin{proof}
The two terms \(f(1/t)\) and \(f(-1/t)\) satisfy the promise of
\cref{thm:tail}.  By \cref{lemma:phase}, both stability properties hold
exactly when the first sign is negative and the second positive.
Conversely, for a defined closed term \(c\), take
\[
    f_c(x)=x(c^2-x^2).
\]
Zero is isolated for every \(c\), and the signs are inward near zero
exactly when \(c=0\).  Multiplying \(f_c\) off zero by
\(\exp(-1/x^4)\) preserves the signs and zeros, and gives a smooth flat
extension.  This proves both reductions.
\end{proof}

The tail problem itself tests \(\ZERO\) since \(1-c^2t\) is eventually
positive exactly when \(c=0\).
Thus \cref{lemma:constants} gives the same arithmetic input for all
three decisions.

\paragraph{Idea of the proof.}
Consider \(\sin(t\sin t)\).  Introduce the angles
\(z=t\bmod 2\pi\) and \(y=t\sin z\bmod 2\pi\).  On an interval where
\(\cos z>1/2\), the velocity of \(y\) is \(\sin z+t\cos z\), whereas
the velocity of \(z\) is one.  Each sufficiently late passage of \(z\)
through a fixed subinterval gives \(y\) time to traverse its circle.
On the other hand, the argument \(2t\sin t+\sin t\) requires no further
angle.  Its sine equals \(\sin(2y+\sin z)\).

Even a known limit of zero leaves the sign undetermined, as in
\(\pm e^{-t}(2+\sin(t\sin t))\).  We use torus density, as in the
computation of limsups in
\cite[Theorems~8--9 and Corollary~10]{VanderHoeven1996}, together with
a local expansion that extracts the size and sign of a leading term.
For related expansions with oscillatory factors see
\cite{SalvyShackell2010,Shackell2017}.  Here we allow arbitrary nesting
in \(\E\) and only need the expansion on a single open box of angles
visited arbitrarily late.

We first analyze expressions with the angles treated as independent
variables.  We then group the angles by speed and show how to insert
each new sine argument, accounting for dependencies on earlier angles.
Finally we give a finite certificate for the sign and for visits to the
chosen box.  This last step avoids having to compute the generic points
or test all the rational independence conditions used in the proof.

\subsection{Asymptotics with the angles fixed}\label{subsec:tail-asymptotics}

Write \(\theta\) for a finite tuple of angle coordinates.  A box \(U\)
is a product of open intervals of width less than \(2\pi\), viewed
locally in the product torus.  A \emph{tube} is a set
\((T,\infty)\times U\), with \(T>0\).  Shrinking a tube means increasing
\(T\), restricting \(U\) to a smaller nonempty box, or both.  We allow
the empty tuple of angles, in which case the box is a point.  Limits
on a tube are taken as \(t\to\infty\), locally uniformly in the angles.
We can make finitely many such estimates uniform on a smaller box by
taking its closure inside the original one.

A term is \emph{tame} on a tube if every subterm is defined throughout
the tube and it is built by the following rules.
\begin{itemize}
\item The initial terms are rational constants, \(t^q\) for \(q\in\Q\),
      and \(\sin\theta_j,\cos\theta_j\).
\item We allow field operations, the real exponential, and sine and
      cosine of arguments bounded on the tube.
\end{itemize}
In particular, a bare \(\theta_j\) is unavailable.  We use rational
powers of the positive variable \(t\) only as auxiliary terms.
Substitution of a rational interior value for an angle preserves this
class, as does differentiation.  The \emph{height} of a term is the
maximum number of exponential gates on a path through its expression
tree.  The chain rule gives derivatives of at most the original height.

A \emph{coefficient} is a real expression over the rationals, independent
of \(t\), formed by field operations, sine, cosine and exponential.
The angles enter only through their sines and cosines.
Both its domain and its values are \(2\pi\)-periodic in each coordinate.
We will use the complex-line argument of \cref{lemma:identity} for
these expressions.  On a complex line through a regular point the
exceptional set of a formula is closed and countable.  Indeed, each
division adds only isolated zeros of its denominator in the complement
of the previous exceptional set.  This complement is connected since
two points can be joined by two segments avoiding a countable set.
Consequently an identity of germs along the line extends to all common
regular points on it.  This applies also to a line with arbitrary real
direction and base point.

We describe a class of analytic functions that will make the
asymptotic representations finite.  A \emph{chart} \(C(\theta,u)\)
near \((\theta_*,0)\) starts with coefficients regular at \(\theta_*\)
and variables \(u_1,\ldots,u_m\).  We allow addition, subtraction,
multiplication, reciprocals of functions nonzero at \((\theta_*,0)\),
and composition with \(\exp,\sin,\cos\).  We also allow substitution
of nonconstant monomials with nonnegative integer exponents for the
\(u_i\), restriction to \(u_i=0\), and the operation
\begin{equation}\label{eq:tail-division}
    L_i C=\frac{C-C|_{u_i=0}}{u_i}
\end{equation}
with its removable value at \(u_i=0\).  Each operation preserves
analyticity near the indicated point.  Every Taylor coefficient in
\(u\) at zero is a coefficient in the preceding sense.  In particular,
\(L_i\) shifts a Taylor index by one, and the recursion for a
reciprocal divides only by the constant term in \(u\).

\paragraph{Choosing the angles simultaneously.}
Call an angle tuple \(\theta_*\) \emph{generic} if each coefficient
defined and zero at \(\theta_*\) vanishes as a germ there.  In each
dimension the generic tuples contain a countable intersection of
dense open sets.  Indeed, cover the domain of each coefficient by
the interiors of closed rational boxes contained in that domain.
On each such box the zero set is closed and nowhere dense unless
the coefficient vanishes identically on the box.  There are only
countably many formulas and boxes.

Later we will add angles, project onto earlier ones and divide phases
by positive integers.  To keep the choices compatible, choose a
sequence \((\xi_n)_{n\in\N}\) such that every tuple
\[
   (\xi_{n_1}/d_1,\ldots,\xi_{n_m}/d_m),
   \qquad n_1,\ldots,n_m\ \text{distinct},\quad d_j\in\N\setminus\{0\},
\]
is generic.  For each choice of indices and divisors the map from
\(\R^\N\) to \(\R^m\) in this display is continuous and open.  The
inverse image of each dense open set above is therefore dense and
open.  Baire's theorem applies to the countably many conditions in
the product space.  We may also prescribe open intervals for any
finite set of initial coordinates.  These centers serve only to prove
existence.  They never occur as constants in our expressions.

\begin{lemma}\label[lemma]{lem:tail-asymptotics}
Given finitely many tame terms on a tube and a generic point
\(\theta_*\) of its angle box, we can shrink the tube about
\(\theta_*\) so that each term \(A\) vanishes identically or has
the exact form
\begin{equation}\label{eq:tail-chart}
    A=t^q e^H C(\theta,u),\qquad
    u_j=t^{q_j}e^{H_j}\longrightarrow 0,\qquad q,q_j\in\Q.
\end{equation}
The chart is analytic near the closed angle box at \(u=0\), and
\(C(\theta,0)\) has a fixed sign and is bounded away from zero there.
Each exponent \(H,H_j\) is zero or a rational linear combination of
arguments of exponential gates of \(A\), of strictly smaller height
than \(A\).  Each nonzero exponent has a fixed sign and magnitude at
least \(c t^\eta\) for some \(c,\eta>0\).  For each \(j\), either
\(H_j=0\) and \(q_j<0\), or \(H_j\) is negative.

Consequently \(A\) has a finite coefficient limit or diverges with
fixed sign and magnitude at least a positive power of \(t\) times a
positive constant.  For each bounded \(A\) with limit \(a(\theta)\)
we can further shrink the tube to obtain
\begin{equation}\label{eq:tail-derivatives}
    \partial_{\theta_j}A\longrightarrow\partial_{\theta_j}a,
    \qquad t\partial_t A\longrightarrow 0.
\end{equation}
\end{lemma}

\begin{proof}
We keep \(\theta_*\) in the interior of the box throughout the proof.
Each restriction involves only finitely many conditions at a time.

\paragraph{Ordering the monomials.}
We induct on height.  At height zero the monomials are \(t^a\),
\(a\in\Q\).  At height \(h>0\), collect the arguments \(E\) of all
exponential gates, including the inner ones.  Each rational linear
combination of these arguments has height at most \(h-1\).  By
induction at \(\theta_*\), each such combination is either bounded
on a neighborhood for large \(t\), or diverges there with fixed sign
and a power lower bound.  The neighborhood may depend on the
combination.

In the rational span of the arguments, take the quotient by the
subspace of combinations bounded at \(\theta_*\) as \(t\to\infty\).
Choose a basis of the quotient represented by arguments
\(B_1,\ldots,B_r\), selecting the basis in order of increasing height
so that it extends the choices for the lower levels.  Use the group
of monomials
\[
    M_{a,b}=t^a\exp\Big(\sum_{i=1}^r b_i B_i\Big),
    \qquad (a,b)\in\Q^{1+r}.
\]
The ratio of two distinct monomials tends to zero or infinity at
\(\theta_*\).  Indeed, a nonzero combination of the \(B_i\) dominates
\(\log t\) in magnitude.  Each finite set of comparisons holds
uniformly on a smaller tube by the lower-height assertion.  In
additive notation the monomials form a totally ordered rational
vector space, where a positive vector represents a monomial tending
to zero.  We call such monomials small.

\paragraph{Extracting the leading term of a chart.}
We give the cancellation argument for any of the groups just
described.  Suppose an expression is a monomial times a chart in
finitely many small monomials.  The latter may satisfy multiplicative
relations.  First we express all of them as nonconstant monomials with
nonnegative integer exponents in independent small monomials.

To see this, orient a rational basis of the ordered space so that
each basis vector is positive.  Consider one of the given positive
vectors.  If its expansion contains \(a v-b w\), with \(v,w\)
distinct basis vectors and \(a,b>0\), replace \(v\) by \(a v-b w\)
when this difference is positive.  Otherwise replace \(w\) by
\(b w-a v\).  The difference is nonzero by independence.  In either
case the new vectors form a positive basis, and their nonnegative
rational span contains the old one by solving for the replaced
vector.  The expansion of the target loses one nonzero coordinate.
After finitely many steps all its coordinates are nonnegative since
the target is positive.  Repeat for the remaining targets.  Dividing
the final basis vectors by a common positive denominator makes every
target coordinate integral.

After this substitution write \(u=(u_1,\ldots,u_m)\) for the independent
small monomials and expand the chart at \(u=0\).  If the chart is a zero
germ, the expression vanishes on a smaller tube.  Otherwise let
\(\mathcal B\) be the componentwise minimal indices of its support,
where support means the indices with nonzero coefficient germs.
Dickson's lemma gives a finite set \(\mathcal B\).  The corresponding
coefficients are all nonzero at \(\theta_*\).  We claim that the chart
can be written using the allowed operations as
\[
    \sum_{\beta\in\mathcal B}u^\beta C_\beta(\theta,u),
\]
where \(C_\beta(\theta,0)\) is the coefficient of \(u^\beta\).
Start with the chart as remainder \(R\).  Process the minimal indices
in any order, setting
\[
    C_\beta=L_1^{\beta_1}\cdots L_m^{\beta_m}R,\qquad
    R\ \gets\ R-u^\beta C_\beta .
\]
By \cref{eq:tail-division} this removes precisely the remaining terms
whose indices dominate \(\beta\) componentwise.  Distinct minimal
indices are incomparable, so no earlier step removed the term at
\(\beta\).  Every support index dominates a minimal one.  Hence the
final remainder is a zero germ and the stated constant terms follow.

Independence gives a unique largest \(u^\beta\) in asymptotic
magnitude among these finitely many monomials.  Factor it out and
use each ratio of a remaining monomial to this one as a new small
variable.  The resulting chart has nonzero constant term at
\(\theta_*\).  All the comparisons used in this extraction persist
on a single smaller tube.

\paragraph{Building the representations.}
Products multiply the outer monomials and the charts.  For a sum take
out the larger monomial and, if the monomials differ, introduce their
smaller-to-larger ratio as a small variable.  Apply the extraction
just proved after any cancellation.  For division first extract the
leading term of the denominator, which is defined and nonzero on the
tube.  We can then invert its chart since its constant term is nonzero.
These rules include subtraction and the initial terms.  A bounded
term so represented is a chart alone.  Indeed, a small outer monomial
can be included among the small variables, and the only monomial of
finite nonzero limit is one.  This covers composition with sine or
cosine of bounded arguments, and finishes the height-zero case.

At an exponential gate write its argument as
\(E=\sum_i b_i B_i+R\), with \(R\) bounded at \(\theta_*\).
By the lower-height induction \(R\) is bounded on a smaller tube and
admits a representation there.  Its monomials lie in our group.
More explicitly, at each height we may work with the list of all
gates through that height available in the original term, using the
successive bases chosen above.  All remainders required for gates of
height \(h\) are linear combinations of their arguments and the basis
arguments.  Their exponential gates belong to the list through height
\(h-1\), so the same construction at that level suffices.  Thus
\(\exp(R)\) is a chart and \(\exp(\sum_i b_i B_i)\) is a monomial.
This completes the induction.  Carrying it out separately for each
original term at the same point ensures that its exponents come from
its own gates.  We can now shrink to a common box with the stated
unit bounds.  The alternatives for the limit follow directly from
\cref{eq:tail-chart}.

\paragraph{Derivatives of bounded terms.}
Apply the representation also to the derivatives in
\cref{eq:tail-derivatives}.  If an angle derivative diverged with
fixed sign, integration on a fixed interior coordinate segment would
contradict boundedness of \(A\).  The same argument for
\(s\partial_s A\) uses
\[
    A(2t,\theta)-A(t,\theta)
       =\int_t^{2t} s\partial_s A(s,\theta)\,\frac{ds}{s}.
\]
Thus all the derivatives in question have finite limits.  Passing to
the limit on the coordinate segments identifies the angle limits as
the derivatives of \(a\).  In the display the left side tends to zero
and the right side tends to the limit of \(t\partial_t A\) times
\(\log 2\).  This gives \cref{eq:tail-derivatives}.
\end{proof}

\subsection{Successive blocks of angles}\label{subsec:tail-recurrence}

We now specify how the angles depend on \(t\).  Group the coordinates
into blocks \(\theta_1,\ldots,\theta_s\), write \(\theta_{<i}\) for
the blocks preceding \(i\), and take a product box \(U_1\times
\cdots\times U_s\).  A phase system consists of vectors of tame terms
\(g_i(t,\theta_{<i})\) on the corresponding lower projections of the
tube.  The actual angles are given successively by
\begin{equation}\label{eq:tail-orbit}
    \theta_i(t)=g_i(t,\theta_{<i}(t))\pmod{2\pi}.
\end{equation}
Block \(i\) need only be evaluated when each preceding angle is in its
box.  A visit to the product box means that all the blocks can be
evaluated and lie in their respective boxes at that time.

The total derivative \(D\) and the velocity vectors \(V_i\) are given
by the triangular recursion
\begin{equation}\label{eq:tail-velocity}
    V_i=\partial_t g_i+
         \sum_{\ell<i}(V_\ell\cdot\nabla_{\theta_\ell})g_i,
    \qquad
    D=\partial_t+\sum_{i=1}^s V_i\cdot\nabla_{\theta_i}.
\end{equation}
Thus \(V_i=Dg_i\) depends only on \(t,\theta_{<i}\).  It gives the
actual velocity of block \(i\) whenever its predecessors are in their
boxes, even while block \(i\) itself is outside \(U_i\).  We use local
angle coordinates for differentiation and take displacements modulo
\(2\pi\) on each torus.

We require a positive speed \(\mu_i\) for each block, equal to a
component of \(V_i\) up to a fixed sign, with
\begin{equation}\label{eq:tail-speeds}
    t\mu_1\longrightarrow\infty,\qquad
    \frac{\mu_i}{\mu_{i+1}}\longrightarrow 0\quad(i<s),\qquad
    \frac{V_i}{\mu_i}\longrightarrow v_i(\theta_{<i}).
\end{equation}
The limits \(v_i\) are vectors of analytic coefficients.  We require
that no nonzero integer linear combination of the components of \(v_i\)
vanish identically on the lower box.  We call a system with these
properties \emph{admissible}, including the empty system.  Admissibility
persists on open subboxes by analyticity.  At every generic point of
the lower box the entries of \(v_i\) are rationally independent as
numbers.  Indeed, a vanishing integer combination would be a coefficient
vanishing as a germ, hence on the entire box.

\begin{lemma}\label[lemma]{lem:tail-recurrence}
The actual angles of an admissible system visit every open product
subbox at arbitrarily large times.
\end{lemma}

\begin{proof}
We induct on \(s\), with the assertion vacuous for the empty tuple.
Write \(w=\theta_{<s}\), \(z=\theta_s\), \(\mu=\mu_s\), \(v=v_s\),
and denote the lower and last targets by \(W_0\) and \(Z\).
Choose a generic \(w_*\in W_0\).  By Kronecker's theorem the linear
flow of direction \(v(w_*)\) is dense on the last torus from every
initial offset.
Indeed, the time average of each nonconstant Fourier mode tends to
zero since its frequency is a nonzero integer combination of the
entries of \(v(w_*)\).  Uniform approximation by trigonometric
polynomials gives the spatial average for every continuous function.
Applying this to a nonnegative continuous function supported in a
given open set with positive integral gives arbitrarily late visits.
Take a smaller open target with closure in \(Z\).  Its translates
by \(-\tau v(w_*)\), \(\tau>0\), cover the torus.  Compactness gives
finitely many such times, bounded by some \(H>0\).  From every offset
one of these times takes the flow into \(Z\) with a common positive
margin \(\rho\) in the sup norm.

Take a closed box \(W\) about \(w_*\) inside \(W_0\) on which
\(\norm{v(w)-v(w_*)}_\infty<\rho/(3H)\).  By induction the lower
angles visit a fixed smaller box with closure in the interior of \(W\)
at arbitrarily late times \(t_0\).  Starting there use the clock
\[
    u(t)=\int_{t_0}^t\mu(s,w(s))\,ds.
\]
While \(w\) stays in \(W\), its velocity in this clock is uniformly
\(o(1)\) by \cref{eq:tail-speeds}.  For sufficiently late starts the
displacement up to \(u=H\) is smaller than the distance from the
starting box to the boundary of \(W\).  Hence a first exit before
that clock time is impossible.  The clock reaches \(H\), since
\(t\mu\to\infty\) by \cref{eq:tail-speeds} and thus \(\mu>1/t\)
there for large \(t\).  When \(s=1\) there are no lower angles and we
can take every sufficiently large \(t_0\).

The last velocity in this clock is \(V_s/\mu\).  For sufficiently
large \(t_0\) its distance from \(v(w)\) is less than \(\rho/(3H)\)
on \(W\).  Integrating from the actual initial offset of \(z\) gives
an error at most \(2\rho/3\) from the chosen linear flow up to time
\(H\).  Thus one of the finitely many times gives a simultaneous
visit.  Only the lower angles had to stay in their box during the
argument.
\end{proof}

\subsection{Variation in the fastest angles}\label{subsec:tail-fast}

Suppose we want to take the sine of a new tame term \(F\).  Its
velocity \(DF\) may have the same order as the speed of the last block,
even though \(F\) itself depends on the last angles.  We will show
that in this case we can remove that dependence up to a bounded
remainder.  This step lets us keep the phase system triangular.

Use \(w,z,\mu,v\) as in the proof of \cref{lem:tail-recurrence} for a
nonempty admissible system.  Fix a generic center \((w_*,z_*)\) and
keep it interior whenever we shrink the tube.  Its projection \(w_*\)
is generic since a coefficient in \(w\) can ignore \(z\).
All coefficients of \(\delta=D/\mu\)
are independent of \(z\).  For a bounded tame term \(U\) with limit
\(a(w,z)\), we have after shrinking
\begin{equation}\label{eq:tail-delta}
    \delta U\longrightarrow v(w)\cdot\nabla_z a(w,z).
\end{equation}
Indeed, the \(t\) contribution is \((t\partial_t U)/(t\mu)\), and
the coefficients of the derivatives in \(w\) tend to zero.  Apply
\cref{eq:tail-derivatives,eq:tail-speeds} to all contributions.

\begin{lemma}\label[lemma]{lem:tail-fast}
If \(F\) is tame and \(\delta F\) is bounded, then all partial
derivatives of \(F\) in the last angles \(z\) are bounded on a
smaller tube.
\end{lemma}

\begin{proof}
We induct on the height of \(F\), allowing arbitrary heights for the
velocities.  Apply \cref{lem:tail-asymptotics} to the derivatives in
\(z\) and to the bounded tame term \(\delta F\).  If the conclusion
fails, some \(G=\partial_{z_j}F\) diverges in magnitude on the
resulting tube.  Since \(\partial_{z_j}\) commutes with \(\delta\),
\cref{eq:tail-derivatives} gives
\(\delta G=\partial_{z_j}(\delta F)=O(1)\).

By \cref{eq:tail-chart} we can write
\[
    G=t^q e^H U,\qquad U=G/(t^q e^H),
\]
where the quotient exhibits \(U\) as a tame term, bounded and
bounded away from zero in magnitude.  Logarithmic differentiation
gives
\begin{equation}\label{eq:tail-logderiv}
    \delta H=\frac{\delta G}{G}-\frac{q}{t\mu}-\frac{\delta U}{U}.
\end{equation}
The right side is bounded by \cref{eq:tail-delta}.  If \(H\ne 0\),
its height is strictly less than that of \(F\) since differentiation
does not increase height.  The induction hypothesis bounds
\(\nabla_z H\) on a smaller tube.  For \(H=0\) the same conclusion
holds directly, covering height zero.

Fix a rational point \(z^0\) in this last angle box and set
\(H_0(t,w)=H(t,w,z^0)\).  Integrating the partial derivatives on
coordinate segments gives a uniform bound on \(H-H_0\).  We use the
derivative bounds on the whole box here, before making any further
restriction.  Write
\[
    G=t^q e^{H_0}\widetilde U,\qquad
    \widetilde U=U\exp(H-H_0).
\]
Again \(\widetilde U\) is tame, bounded and bounded away from zero in
magnitude.  On a smaller tube it has a nonvanishing coefficient limit
\(c(w,z)\).  Applying \cref{eq:tail-logderiv} to the new factorization,
the first two terms on the right tend to zero, and the last has a
limit by \cref{eq:tail-delta}.  Thus \(\delta H_0\) has a finite limit
\(\lambda(w)\), independent of \(z\), and
\begin{equation}\label{eq:tail-transport}
    v(w)\cdot\nabla_z c(w,z)+\lambda(w)c(w,z)=0.
\end{equation}

We need only the slice \(w=w_*\).  Write \(v_*=v(w_*)\) and
\(c_*=c(w_*,z_*)\ne0\).  By \cref{eq:tail-transport},
\[
    c(w_*,z_*+s v_*)=c_*e^{-\lambda(w_*)s}
\]
for real \(s\) near zero.  The complex-line argument extends this
identity to every regular \(s\).  The entries of \(v_*\) are rationally
independent, so \(z_*+s v_*\) returns arbitrarily late to any
neighborhood of \(z_*\) modulo \(2\pi\).  Along a sequence of such
returns converging to \(z_*\), the left side is eventually regular
and tends to \(c_*\) by periodicity and continuity.  Thus
\(\lambda(w_*)=0\).  Approximating each point of the last box by
the same dense line now gives \(c(w_*,z)=c_*\) throughout that box.

It remains to rule out this nonzero constant as a limiting derivative.
Fix a rational \(b\) in the current \(z_j\) interval, and let
\(z^{(b)}\) be \(z\) with that coordinate replaced by \(b\).  Put
\[
    A(t,w,z)=\frac{F(t,w,z)-F(t,w,z^{(b)})}{t^q e^{H_0(t,w)}} .
\]
Since \(\partial_{z_j}A=\widetilde U\) is bounded and \(A=0\) at
\(z_j=b\), the mean value theorem bounds \(A\) on the tube.
This tame term therefore has a coefficient limit \(a(w,z)\) on a
smaller tube.  By \cref{eq:tail-derivatives},
\(\partial_{z_j}a(w_*,z)=c_*\) near \(z_*\).  Along the \(j\)th
coordinate line through \(z_*\), the coefficient agrees locally with
an affine function of slope \(c_*\).  The identity continues to
the point translated by \(2\pi\), where periodicity gives the same
value as at \(z_*\).  Hence \(2\pi c_*=0\), a contradiction.
\end{proof}

\subsection{Inserting a new phase and lifting a term}\label{subsec:tail-insertion}

We allow two changes to an admissible system besides restricting its
boxes.  We may insert new blocks or components, in which case old
functions ignore the new coordinates.  We may also replace an old
phase vector \(g_i\) by \(g_i/d\) for a positive integer \(d\),
pulling back its old angles by
\(\theta_i=d\theta_i'\bmod 2\pi\).  Choose an open box on which this
multiplication maps bijectively onto the old box or a subbox.
The addition formulas express the old sine and cosine coordinates as
polynomials in the new ones.  All functions depending on the old
coordinates are pulled back, including the phase functions of higher
blocks.  The chain rule shows that the total derivative of a pulled
back term is the pullback of its old derivative.  Indeed the new
velocity of the rescaled block is \(V_i/d\), and differentiation of
the angle substitution supplies the factor \(d\).  Its speed can be
taken to be \(\mu_i/d\).

Choose a sequence as in \cref{subsec:tail-asymptotics}, prescribing
the initial coordinates to lie in the given angle box.  Use those
coordinates as the initial center.  When we insert an angle we use
an unused index.  When we divide a phase by \(d\), we divide the
corresponding center by \(d\)
and take the local inverse about that point.  In a recursive call on
lower blocks we reserve all indices of the higher blocks.  Thus every
projection and every tuple obtained on reattaching the higher blocks
is generic.  We always shrink about the current center.

\begin{lemma}\label[lemma]{lem:tail-insert}
Given an admissible system and a tame term \(F\) on its tube, we can
make the preceding changes to obtain an admissible system in which
the pulled back term satisfies
\begin{equation}\label{eq:tail-decomposition}
    F=B+\sum_{i,j} k_{ij} g_{ij}(t,\theta_{<i}),\qquad k_{ij}\in\Z,
\end{equation}
where \(B\) is bounded and tame and \(g_{ij}\) are the components
of the new phase vectors.  The equality holds throughout the new tube.
\end{lemma}

\begin{proof}
We induct on the number \(s\) of old blocks, keeping the additional
estimate
\begin{equation}\label{eq:tail-added}
    |D g_{\rm new}|
      =O\Big(|DF|+1/t+\sum_{i=1}^s\mu_i\Big)
\end{equation}
for each added component \(g_{\rm new}\).  On the right we use the
old quantities pulled back to the new tube.  The estimate ensures that
components inserted among the lower blocks remain slower than the
blocks above them.

By \cref{lem:tail-asymptotics} we can first shrink so that \(F\) is
bounded or its magnitude has a power lower bound.  In the bounded
case take \(B=F\) and all integers zero.  If \(F\) is unbounded and
\(s=0\), apply the lemma to \(tF'(t)\).  Boundedness would imply
\(F=O(\log t)\) by integration, contradicting the lower bound.
Hence \(t|F'|\to\infty\) with fixed derivative sign.  We can insert
\(F\) as a single first block with speed \(|F'|\) and \(B=0\).

For \(s>0\) again write \(w,z,\mu,v\) for the lower angles, last
angles, last speed and limiting direction.  Let \(g\) denote the
last phase vector.  Apply \cref{lem:tail-asymptotics} to \(DF/\mu\).
If its magnitude diverges, append \(F\) in its own last block with
speed \(|DF|\), choosing the fixed sign of the derivative.  The new
limiting direction is \(1\) or \(-1\), and
\cref{eq:tail-speeds,eq:tail-added} hold.

If \(DF/\mu\) is bounded, \cref{lem:tail-fast} allows us to fix \(z\)
at a rational point of a smaller box and write
\[
    F=F_0(t,w)+R(t,w,z),
\]
where the remainder \(R\) is bounded by integration in \(z\).
By \cref{eq:tail-delta}, \(DR=O(\mu)\) after shrinking.  Thus
\(DF_0/\mu\) is bounded and has a finite coefficient limit \(a(w)\)
on a smaller lower box.

If \(a\) and the entries of \(v\) are rationally independent as
functions, append \(F_0\) to the last block with the same speed
\(\mu\).  Its enlarged limiting vector is \((v,a)\), the remainder
is \(R\), and \(|DF_0|\le |DF|+O(\mu)\) gives \cref{eq:tail-added}.

Otherwise the independence of the entries of \(v\) gives
\(a=\sum_j r_j v_{s,j}\) with \(r_j\in\Q\), where \(v_{s,j}\) are
the components of \(v=v_s\).  Define on the lower system
\[
    P=F_0-\sum_j r_j g_{s,j},\qquad DP=o(\mu).
\]
For a common positive denominator \(d\) of the \(r_j\), replace the
last phase vector by \(g/d\).  The subtracted sum is now an integer
combination of its components.  Insert \(P\) recursively among the
lower blocks, pulling back the retained last block under all changes
of lower variables.  By the induction estimate, each added lower
velocity has magnitude
\[
    O\Big(|DP|+1/t+\sum_{i<s}\mu_i\Big)=o(\mu)
\]
by \cref{eq:tail-speeds}.  Thus the last block remains separated from
the lower ones, even after division of its speed by \(d\).
Independence of its limiting vector persists since the map to the
old lower coordinates has open image locally.  For
\cref{eq:tail-added} at the present level use \(Dg=O(\mu)\) and
\(DR=O(\mu)\) to obtain \(|DP|\le |DF|+O(\mu)\).  Adding \(R\) to
the bounded remainder for \(P\) gives \cref{eq:tail-decomposition}.
\end{proof}

We call a term on the tube a \emph{representative} of an input
subterm if it agrees with that subterm whenever the phases visit
the box at sufficiently large \(t\).  The following consequence
provides the objects we will search for.

\begin{lemma}\label[lemma]{lem:tail-lift}
For an input satisfying the promise of \cref{thm:tail} there is an
admissible system on whose tube every input subterm has a tame
representative and the output representative has a strict fixed sign.
The representatives can be obtained by copying arithmetic and
exponential gates and applying \cref{eq:tail-decomposition} at each
sine gate.
\end{lemma}

\begin{proof}
Start with the empty system and process the input from its leaves,
keeping the chosen centers from one gate to the next.
At a division apply \cref{lem:tail-asymptotics} to the representative
of the denominator.  If it vanished identically on the resulting
tube, \cref{lem:tail-recurrence} would give arbitrarily large arguments
at which the original denominator vanished.  This contradicts the
promise on the domain, which applies to all subterms.  Shrink the
tube so that division is defined throughout.  The other arithmetic
gates and exponentials preserve tameness directly.

At a sine gate apply \cref{lem:tail-insert} to the representative of
its argument.  Pull back all earlier representatives under the
changes of variables.  A visit of the new phases projects to a visit
of the old ones by \cref{eq:tail-orbit}.  On the new orbit the required
sine equals
\begin{equation}\label{eq:tail-lift}
    \sin\Big(B+\sum_{i,j} k_{ij}\theta_{ij}\Big).
\end{equation}
Expand by the addition formulas, using only the sine and cosine of
\(B\) and of the individual angles.  This gives a tame representative
because \(B\) is bounded.  Any later division of a phase by \(d\)
multiplies its integer coefficient here by \(d\), preserving the
decomposition with the pulled back remainder.

Finally apply \cref{lem:tail-asymptotics} to the output.  An
identically zero representative again contradicts the promise by
recurrence.  Thus it has a strict fixed sign on a smaller tube.
\end{proof}

\subsection{Finite certificates for bounds and recurrence}\label{subsec:tail-certificates}

We search for a lifted expression of fixed strict sign on a tube and
for a proof that the phases visit its angle box arbitrarily late.
The first certificate gives bounds on the tube.  The second uses
such bounds to control the motion of the angles.  The verifier need
not decide tameness or rational independence.

In this subsection boxes have rational endpoints.
A bound or a regularity assertion on a box means that it holds on
the closure for all sufficiently large \(t\), with a common threshold.
A limit means uniform convergence there.  The certificate will never
need to specify a threshold.  All checks involve finite data, and the
only oracle used is \(\ZERO\).

\paragraph{Exact identities.}
For two ordinary elementary expressions with auxiliary powers
\(t^q\), substitute \(t=s^d\), \(s>0\), for a common positive
denominator \(d\).  All powers of \(s\) are then integral.  Also
\(\cos a=1-2\sin^2(a/2)\).  Supply a rational point with \(s>0\) at
which every subterm on both sides is defined.  The domain check
proceeds from the leaves, testing each divisor by \(\ZERO\) after
checking its operands.  Apply the polynomial differential ideal
test of \cref{lemma:identity}, based on \cite[Section~5]{Boreale2019},
to decide equality of the two germs at that point.  By the same
lemma equality then holds at every common regular point.  In
particular the sample can lie below the unknown threshold.  Conversely,
an identity valid on an open tube always admits such a rational
sample after substitution.

\paragraph{Evaluating a chart by ordinary expressions.}
To apply the identity test to \cref{eq:tail-chart} we must eliminate
the operations involving removable values.  We explain how to compute
the Taylor polynomial of any prescribed finite order in the small
variables at a point where some of them are zero and the others
positive.  The positive coordinates and the angles remain symbolic.
The output coefficients are ordinary elementary expressions evaluated
where all chart units remain nonzero.

Use Taylor arithmetic for the ordinary gates.  For a restriction set
the corresponding coordinate and its increment to zero.  A monomial
substitution sends the given face to a known face, since a product
vanishes exactly when a factor of positive exponent vanishes.  Compose
the truncated Taylor polynomials at those base points.  For \(L_i C\)
at a point with \(u_i=0\), request one more order of the child and
shift the index in \(u_i\) by one.  At \(u_i>0\) use
\cref{eq:tail-division} and evaluate the restricted child on the face
with \(u_i\) also set to zero.  Each request goes to a proper
subexpression and needs only finitely many coefficients.  In
particular we obtain both \(C(\theta,0)\) and an ordinary expression
for \(C(\theta,u)\) at positive \(u\).

Check that every coefficient formula in the chart is regular on the
closed angle box.  At zero small variables check that each reciprocal
has denominator bounded away from zero and that the final constant
term has the claimed strict sign.  These are finite checks by
rational interval enclosures on subdivisions of the closed box.
For a strict inequality on a compact box of regularity, sufficiently
fine subdivision and sufficiently high precision succeed, by continuity
and convergence of the elementary interval enclosures.  One can
include the subdivisions and precision in the certificate.

These checks imply by induction that the chart is analytic on a
neighborhood of the closed box at \(u=0\).  Compactness supplies a
common neighborhood in the small variables.  All face evaluations
above are regular for sufficiently small positive \(u\).  Indeed,
every monomial substitution tends to zero with its inputs, and the
extra divisions are only by positive coordinates.  Thus the ordinary
expression for the chart can be used on a tail as soon as smallness
of the \(u_j\) has been certified.

\paragraph{Checks for bounds on a tube.}
Suppose \(A\) has already been certified regular on the box.  For an
exact zero use the identity test.  Otherwise supply a representation
\cref{eq:tail-chart} with the preceding chart checks and an exact
identity test of its ordinary expression against \(A\).  Require
each exponent \(H,H_j\) to be syntactically zero or a rational linear
combination of arguments of exponential gates of \(A\).  These
expressions inherit their domains from \(A\).  Use the following
recursive rules.
\begin{enumerate}
\item For each small variable require \(H_j=0\) and \(q_j<0\), or
      certify positive power growth of \(-H_j\).  Positive power
      growth means an eventual lower bound \(c t^\eta\) for some
      \(c,\eta>0\).
\item To certify positive power growth of \(A\), require a positive
      chart unit and either \(H=0,\ q>0\) or a certificate of
      positive power growth of \(H\).
\item To certify \(A\to0\), use an exact zero or require the outer
      monomial to be small by the rule in item~1.  For a strict
      sign of \(A\) use the sign of the chart unit alone, since the
      outer monomial is positive.
\end{enumerate}
To certify regularity itself, process the given terms from their
leaves, certifying a strict sign of each denominator once that
denominator is regular.  Only finite trees of checks are accepted.

\paragraph{Checks for visits to a box.}
Allow any triangular system given by the syntax of tame terms with
the boundedness requirement on sine and cosine arguments dropped.
Require regularity of each phase on the corresponding lower projection
of the target box.  Compute the velocities by \cref{eq:tail-velocity}.

For a nonempty system write \(W_0,Z\) for the lower and last targets.
Choose a closed rational lower box \(W\) inside \(W_0\), and a start
box with closure in the interior of \(W\).  Write \(V_{<s}\) for the
concatenated lower velocities.  Supply a signed component \(\mu\) of
\(V_s\), a rational vector \(p\) of the last block dimension \(k\),
and a rational \(\varepsilon>0\).  Certify on \(W\) that
\begin{equation}\label{eq:tail-finite}
    \mu>1/t,\qquad
    \norm{V_s/\mu-p}_\infty<\varepsilon,\qquad
    V_{<s}/\mu\longrightarrow 0.
\end{equation}
Use the preceding rules componentwise, testing the first inequality
before division by \(\mu\).  For the first block omit the lower
boxes and the last condition.

Supply finitely many rational times \(\tau\in[0,H]\) for a rational
\(H>0\).  Require that from every offset on the last torus some
translation by \(\tau p\) reaches \(Z\) with margin greater than
\(H\varepsilon\) in the sup norm.  For a finite check, cover
\([0,1]^k\) by finitely many closed rational boxes.  For each box
supply a listed \(\tau\) and \(m\in\Z^k\) such that for every \(a\)
in that box,
\[
    2\pi a+\tau p-2\pi m+[-H\varepsilon,H\varepsilon]^k
         \ \subset\ Z.
\]
In each coordinate form a grid from \(0,1\) and all supplied box
endpoints in \([0,1]\).  Check that each closed cell of the product
grid lies in one of the supplied boxes.  Require rational enclosures of
\(\pi\) of sufficient precision to certify strict inclusion
coordinatewise.  Recurse on the lower system with the start box as
its target.  The empty system needs no certificate.

\paragraph{Soundness.}
Read each tree of bounds from its leaves upward.  Exponentiating a
positive power of \(t\) dominates every fixed power of \(t\).
Consequently the rules for the small variables imply uniform
convergence to zero.  The chart is then defined, bounded and bounded
away from zero in magnitude, with the certified sign.  The identity
test transfers its representation to the entire box for sufficiently
large \(t\).  Multiplication by the outer monomial gives the asserted
sign, growth or convergence.  These implications use only the checked
conditions, even for candidates with unbounded sine arguments.

For visits, induct on the number of blocks.  From arbitrarily late
visits to the start box repeat the clock argument of
\cref{lem:tail-recurrence}.  The lower angles remain in \(W\) until
clock time \(H\) by the uniform drift bound in \cref{eq:tail-finite},
and \(\mu>1/t\) ensures that the clock reaches \(H\).  The last
angle differs from the translation by \(\tau p\) by at most
\(H\varepsilon\), so the cover gives a visit.

\paragraph{Completeness.}
Consider finitely many tame terms on an open tube with required
strict signs or limits zero valid there.  Fix a generic center in
the angle box.  Apply \cref{lem:tail-asymptotics} to the terms and
their divisors about that center.  Each divisor has a strict sign
after restriction since the terms are regular.  Every recursive
growth request in the resulting representations concerns a term of
strictly smaller height.  Hence the trees are finite.  The chart and
domain checks succeed on a common closed rational box about the
center, small enough to lie in all the resulting neighborhoods.
The same holds for terms on lower projections since the projected
centers are generic.

Now take an admissible system and a target box on which the phase
domains have been certified.  All smaller boxes inherit these checks.
Choose a generic \(w_*\) in the lower target and take the finite
times and positive margin \(\rho\) from \cref{lem:tail-recurrence}.
Fix a rational \(H\) strictly larger than all those times.  Choose rational
\(\varepsilon>0\) with \(H\varepsilon<\rho/4\).  Approximating the
times and \(v(w_*)\) by rational times and \(p\) sufficiently closely
keeps the margin above \(\rho/2\) and gives
\(\norm{p-v(w_*)}_\infty<\varepsilon/3\).  The strict cover condition
therefore holds on an open neighborhood of each offset with one
choice of time and period correction.  Compactness gives a finite
rational subdivision as required.  By continuity and
\cref{eq:tail-speeds}, the conditions in \cref{eq:tail-finite} hold
on a sufficiently small lower box about \(w_*\) for large \(t\).
The preceding chart rules certify them on a smaller closed rational
box \(W\) with nonempty interior.  Only now choose the start box.
Certifying convergence of the lower drift to zero allows this
shrinking regardless of the distance from the start box to the
boundary of \(W\).  The lower system is admissible on its own
projection, so the same construction applies recursively.

\begin{proof}[Proof of \cref{thm:tail}]
Enumerate candidate triangular systems, target boxes and integers
\(k_{ij}\) for each sine gate of the input.  Construct representatives
from the leaves.  If \(A\) is the representative of a sine argument,
form the literal expression
\[
    B=A-\sum_{i,j} k_{ij}g_{ij}(t,\theta_{<i})
\]
and use the addition formulas in \cref{eq:tail-lift}.  Copy the other
gates on their lifted operands.  Thus agreement on the orbit follows
from \cref{eq:tail-orbit} for every choice of the integers wherever
the terms are defined.

Require certificates of the domains of all phases on their lower
projections and of every lifted gate on the full box.  Require also
a strict sign of the lifted output and the certificate of visits to
the box.  Each accepted certificate gives the indicated sign of
\(F(t)\) at arbitrarily large \(t\), so continuity and the promise
imply that it is the eventual sign.

Conversely, \cref{lem:tail-lift} provides a system and integers for
which every literal remainder \(B\) is bounded and tame.  Indeed,
rescaling an earlier phase simply multiplies its integer coefficient,
and the addition formulas give the same representatives after pulling
back.  The domain and sign checks therefore succeed on some common
smaller rational box.  For that target the admissible system admits
a certificate of visits.  Subsequent restrictions of lower start
boxes in the recursion leave all previous bounds in force.

Interleave the searches for both signs, including the regular samples
and interval enclosures in the finite data.  Some certificate succeeds
on every promised input, and two successful certificates cannot give
opposite signs.  This proves the theorem.
\end{proof}

\section{Computing the region of attraction}\label{sec:basin}

Suppose throughout this section that the origin is locally
asymptotically stable. We distinguish three tasks. The first is to
produce one inner radius. The second is to decide whether a specified
rational initial state belongs to $\roa(f)$. The third is to approximate
both endpoints when $\roa(f)$ is bounded. All three tasks have uniform
solutions for analytic inputs. For smooth inputs even the first task
can be impossible.

\subsection{What one inner radius gives}

\begin{proposition}\label[proposition]{prop:inner}
For the smooth inputs of \cref{sec:intro}, computing an inner radius
and enumerating rational open intervals with union $\roa(f)$ are
equivalent by uniform algorithms. Given an inner radius, one can
also decide rational membership and compute each endpoint promised
finite under \eqref{eq:sc}.
\end{proposition}

\begin{proof}
From an enumeration wait for an interval containing zero and choose
a smaller symmetric interval. Conversely, let $\delta>0$ be an inner
radius. For rational $q\ge\delta/2$, \cref{lemma:phase} gives
\begin{equation}\label{eq:inner}
 q\in\roa(f)\quad\Longleftrightarrow\quad
    \min_{x\in[\delta/2,q]}|f(x)|>0 .
\end{equation}
On the left use $[q,-\delta/2]$ for $q\le-\delta/2$.
The strict inequality can be certified by subdivision whenever true.
Interleave the searches over rational $q$ and include all rationals in
$(-\delta,\delta)$. Output each $(a,b)$ with $a<0<b$ once both endpoints
have been found to belong. Their union is the entire region of
attraction by \cref{lemma:phase}.

Under \eqref{eq:sc}, \cref{lemma:compact} decides \eqref{eq:inner}
including equality of the minimum to zero. If the right endpoint is
finite, double the distance from zero starting at $\delta/2$ until the
first negative membership answer. Bisection then gives the endpoint
to any prescribed precision. The same argument on the left completes
the proof.
\end{proof}

\begin{corollary}\label[corollary]{cor:analytic-basin}
Under \eqref{eq:sc}, for analytic inputs one can produce an inner
radius, decide rational membership and compute both endpoints of a
bounded region of attraction. Whether the region is bounded is
undecidable, even for entire fields with $f'(0)=-1$ and a supplied
inner radius.
\end{corollary}

\begin{proof}
Combine \cref{lemma:constants,thm:analytic,prop:inner}. For the last
assertion use \cref{thm:entire}. In that construction the field is odd
and either has no nonzero equilibrium or has a pair of equilibria on
opposite sides of the origin. Thus the region is either $\R$ or bounded.
\end{proof}

\subsection{Uniform computation without an inner radius}

\begin{theorem}\label{thm:roa}
For smooth inputs with LAS promised, deciding membership of $1/2$
in the region of attraction is $\Pi^0_1$-complete even when the
region is promised bounded. On the bounded class, computing both
endpoints has Turing degree $\halt$. These upper bounds use
\eqref{eq:sc}.

There is a fixed family of odd smooth fields, flat at zero and
indexed by one natural number, each with finitely many equilibria
and a region of attraction $(-R_e,R_e)\subseteq(-1,1)$, on which
the following tasks admit no uniform algorithm.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Produce any rational $\sigma>0$ such that $\sigma\le R_e$.
\item Approximate $R_e$ with absolute error at most $1/4$.
\end{enumerate}
These impossibility results and the lower bounds require no
transcendence assumption.
\end{theorem}

\begin{proof}
First, for rational $q>0$,
\[
 q\in\roa(f)
 \quad\Longleftrightarrow\quad
 \forall m\ge1\quad f(x)<0\ \text{for every }x\in[q/m,q].
\]
This follows from \cref{lemma:phase}. The reflected criterion applies
to $q<0$. By \cref{lemma:compact} these are $\Pi^0_1$ tests, uniformly
in $q$ and the input. A halting oracle decides membership, so doubling
and bisection give the claimed upper bound on the bounded class.

For the lower bounds, take the relation $U$ in \cref{thm:encoding}
to consist of the pairs $(e,n)$ such that program $e$ on its own
index halts for the first time at step $n$. Thus $U_e$ is empty or
a singleton. With the corresponding $Q_e$ define
\begin{equation}\label{eq:basin-family}
 g_e(x)=-x\exp(-1/x^4)Q_e(1/x)^2
              \left(\frac{1-x^2}{1+x^2}\right)^2\quad(x\ne0),
 \qquad g_e(0)=0 .
\end{equation}
The argument for \eqref{eq:flat-family} proves smoothness and flatness.
The last factor vanishes at $\pm1$ and is positive elsewhere. Each
$Q_e$ has only finitely many zeros. Thus every origin is isolated and
locally asymptotically stable, and every solution is forward complete
since $xg_e(x)\le0$. By oddness and \cref{lemma:phase}, the radius is
\[
 R_e=\min\bigl(\{1\}\cup\{1/r:r>0,\ Q_e(r)=0\}\bigr).
\]
Consequently,
\begin{equation}\label{eq:basin-gap}
\begin{aligned}
 e\notin K &\ \Longrightarrow\ R_e=1,\\
 e\in K\text{ with first halting step }n
       &\ \Longrightarrow\ 0<R_e\le\frac{1}{\pi\max\{1,n\}}<\frac13 .
\end{aligned}
\end{equation}
Membership of $1/2$ is therefore equivalent to $e\notin K$. The two
cases in \eqref{eq:basin-gap} are also distinguished by comparing any
approximation to $R_e$ of error at most $1/4$ with $2/3$. This proves
(ii) and the claimed hardness for membership and endpoints.

Finally suppose $\sigma>0$ is any answer to (i). If the machine ever
halts, \eqref{eq:basin-gap} forces $n\le1/\sigma$. Simulating it
through step $\lceil1/\sigma\rceil$ thus decides whether it ever
halts. This proves (i).
\end{proof}

In this family all local stability answers are affirmative and all
global answers are negative. Even all the derivatives at zero agree.
The information that distinguishes the two cases in
\eqref{eq:basin-gap} concerns the distance to the nearest competing
equilibrium. \Cref{prop:inner} explains why the construction cannot
give the same lower bound for bounded regions if one supplies a
positive lower bound on this distance.

\begin{remark}\label[remark]{rem:individual}
Each individual $R_e$ in \eqref{eq:basin-gap} is a computable number.
There exists a rational closed interval in $(0,\infty)$ with $R_e$ in
its interior and no other zero of $g_e$. With that interval fixed,
search for an open rational subinterval of the requested width and
certify that $g_e$ is nonzero on the compact remainder. Such a
certificate exists by isolation and can be found by subdivision.
The choice of the original interval is specific to $e$. This agrees
with Zhong's result for individual scalar basins with finitely many
equilibria~\cite[Proposition 2.2]{Zhong2009}.
\end{remark}

\subsection{How many equilibria suffice?}\label{sec:count}

The family in \cref{thm:roa} has finitely many equilibria in each
instance. Its construction gives no uniform bound on their number.
We now impose such a bound and require every equilibrium to be
\emph{hyperbolic}, that is, $f'(a)\ne0$ whenever $f(a)=0$.

\begin{theorem}\label{thm:count}
Suppose that the origin is locally asymptotically stable, its region
of attraction is bounded and all equilibria are hyperbolic. Count
the distinct equilibria on $\R$, including the origin.
\begin{enumerate}[label=\textup{(\roman*)}]
\item With at most four equilibria, one can compute an inner radius
and both endpoints of the region of attraction.
\item With at most five equilibria, no algorithm can produce an inner
radius or even approximate the right endpoint to absolute error $1/4$.
Deciding whether $1/2$ belongs to the region of attraction is
$\Pi^0_1$-complete. These conclusions hold even if the Taylor series
of $f$ at zero is $-x$ and the left endpoint is $-1$.
\end{enumerate}
Only the membership upper bound uses \eqref{eq:sc}.
\end{theorem}

\begin{proof}[Proof of \cref{thm:count}\textup{(i)}]
Boundedness requires at least one equilibrium on each side of zero.
Hence each side has at most two. On the right, $f$ starts negative
and changes sign at each zero. Any rational pair $0<a<b$ with
$f(a)<0<f(b)$ therefore brackets the \emph{first} positive zero.
Indeed, a positive value at $b$ places it beyond the first zero and
before any second zero. Such brackets exist with arbitrarily small
width. Search over rational pairs and precisions in parallel, accepting
only certified strict signs. Apply the same search to $-f(-x)$ on the
other side. The smaller of the two inner distances gives an inner
radius, and the brackets give both endpoints to arbitrary precision.
\end{proof}

With an upper bound of five, two additional zeros can lie between the
origin and the smallest positive sampling point without changing the
sign at that point. We encode a halting computation by exactly two
simple zeros. The construction in
\cref{sec:encoding} can revisit the same witness many times. Here we
assign it a single short interval and control the variation of the
formula throughout the part of that interval where zeros can occur.

\begin{lemma}\label[lemma]{lem:pair}
There is a fixed expression $H(e,t)$ in $\E$ with a natural parameter
$e$, defined for all real $t$, such that each derivative of $H_e(t)$
has at most polynomial growth in $|t|$ and $H_e(t)\ge2$ for all
sufficiently large $|t|$. If program $e$ never halts on its own index,
$H_e(t)=1$ has no solution. If it first halts at step $n$, the equation
has exactly two solutions. Both are simple and exceed $\max\{3,n\}$.
\end{lemma}

\begin{proof}[Proof of \cref{thm:count}\textup{(ii)} given \cref{lem:pair}]
For $x\ne0$ set $t=1/x$ and define
\begin{equation}\label{eq:five-field}
 f_e(x)=x\left(\exp\big((1-t^4)(H_e(t)-1)\big)-1\right),
 \qquad f_e(0)=0 .
\end{equation}
For large $|t|$ the exponent is at most $1-t^4$. Each derivative
of the exponential with respect to $x$ is bounded near zero by
$\exp(1-t^4)$ times a polynomial in $|t|$. Hence $f_e(x)+x$ extends
smoothly through zero with every derivative zero. In particular
$f_e'(0)=-1$.

The equilibria at $\pm1$ are simple since $H_e(\pm1)\ne1$. Each
solution of $H_e(t)=1$ gives another simple equilibrium at $1/t$,
since $1-t^4\ne0$ there and inversion has nonzero derivative. These
exhaust the equilibria. Thus $\roa(f_e)=(-1,R_e)$, where $R_e=1$
in the nonhalting case and $R_e$ is the smaller of the two reciprocals
otherwise. In the latter case $R_e<1/3$ and $nR_e\le1$.
Thus $1/2\in\roa(f_e)$ exactly when $e\notin K$. An approximation
to $R_e$ of error at most $1/4$ distinguishes the same two cases
by comparison with $2/3$. Given any inner radius $\sigma$, we could
decide halting by simulating the program through step
$\lceil1/\sigma\rceil$. The membership upper bound follows from
\cref{thm:roa}.
\end{proof}

\begin{proof}[Proof of \cref{lem:pair}]
\emph{One lattice point per computation.}
Apply polynomial single-fold representation~\cite[Theorem~1.1]{SingleFold2026}
to the relation that $n$ is the first halting step of program $e$ on
its own index. Include $n$ as the first coordinate of the witness.
We obtain an integer polynomial $p(e,k)$ with at most one solution
$k\in\N^m$ for each $e$. A solution exists exactly when $e$ halts,
and then $k_1=n$. Here uniqueness matters. To retain it we impose
nonnegativity directly, without introducing four-square representations.

Write $P_e(z,y)=z^d p(e,y/z)$ in expanded polynomial form, with
$d\ge\deg_k p$. For a positive integer $L$ and
$X=(t,z,y_1,\ldots,y_m)$ define
\begin{equation}\label{eq:pair-score}
\begin{aligned}
 C_{e,L}(X)&=tz-(L+e)z^2-\sum_{i=1}^m y_i^2,\\
 \phi(v)&=\frac{8}{1+\exp(100(m+1)(v+1))},\\
 A_{e,L}(X)&=4(z-3)^2+4C_{e,L}(X)^2+4P_e(z,y)^2
                +\sum_{i=1}^m\phi(y_i).
\end{aligned}
\end{equation}
At $X=(\pi a,\pi,\pi k)$ with $a\in\N$ and $k\in\N^m$, the two
polynomial residuals are
\[
 C_{e,L}(X)=\pi^2(a-L-e-\|k\|_2^2),\qquad
 P_e(\pi,\pi k)=\pi^d p(e,k).
\]
Consequently $A_{e,L}(X)\le3$ forces both residuals to vanish.
Conversely, for a witness $k$ put
\begin{equation}\label{eq:pair-target}
 T=\pi(L+e+\|k\|_2^2),\qquad X_*=(T,\pi,\pi k).
\end{equation}
Then $A_{e,L}(X_*)<1/4$, since
$\sum_i\phi(\pi k_i)\le8m\exp(-100(m+1))$.

\emph{One real variable.}
Let $M=m+2$. Define
\begin{equation}\label{eq:pair-chain}
 s_0(t)=t,\qquad s_{j+1}(t)=t^D\sin s_j(t)\quad(0\le j<M).
\end{equation}
Use $X(t)=(s_0(t),\ldots,s_{M-1}(t))$ in the order of
\eqref{eq:pair-score} and put
\[
 u(t)=s_M(t),\qquad H_e(t)=A_{e,L}(X(t))+u(t)^2 .
\]
Every derivative of $\phi$ is bounded, since the derivative of
$(1+\exp v)^{-1}$ is a polynomial in that function. The chain rule
therefore gives the required polynomial growth. All constants in the
formula are integers.

We specify how to choose $D$ and $L$. Below, $\|\cdot\|$ denotes the
maximum norm. Since the polynomial terms in \eqref{eq:pair-score}
are polynomial also in $e,L$, there are constants $B>0$ and
$b\in\N$ such that for $v\ge1$, $L,e\le 2v$ and
$\|X\|,\|Y\|\le4v$,
\begin{equation}\label{eq:pair-lip}
 |A_{e,L}(X)-A_{e,L}(Y)|\le Bv^b\|X-Y\|.
\end{equation}
Choose $D\ge b+5$ and then $L\ge100$ so large that for all $v\ge L$,
\begin{equation}\label{eq:pair-scales}
 8v^{1-D}\le1/4,\qquad 8Bv^{b-D}\le1/(4v),\qquad
 D(v+1)^{D-1}\le v^D/8 .
\end{equation}
We may increase $L$ further in the estimates below.

\emph{Locating every low value.}
Suppose $H_e(t)\le2$ and write $(t,z,y)=X(t)$. Then $2\le z\le4$,
$|C_{e,L}|\le1$, $|u(t)|\le2$ and each $y_i\ge-1$,
since $\phi(v)\ge4$ for $v\le-1$. In particular
\[
 t\ge (L+e)z-1/z\ge L+e,\qquad
 \|y\|_2^2\le 4t+1,\qquad \|X(t)\|\le t .
\]
Each coordinate is followed in \eqref{eq:pair-chain} by one of
magnitude at most $t$. Its distance to the nearest multiple of $\pi$
is therefore at most $2t^{1-D}$, by
$\operatorname{dist}(v,\pi\mathbb Z)\le2|\sin v|$.
The rounded point has the form $Y=(\pi a,\pi,\pi k)$ with
$a\in\N$ and $k\in\N^m$. The bound on $z$ fixes its multiple, and
the lower bounds on the $y_i$ exclude negative multiples.
By \eqref{eq:pair-lip} and \eqref{eq:pair-scales}, the change in $A_{e,L}$
is at most $1/4$. Hence $A_{e,L}(Y)<3$ and $Y$ must be the unique
point $X_*$ in \eqref{eq:pair-target}. We have proved
\begin{equation}\label{eq:pair-low}
 H_e(t)\le2\quad\Longrightarrow\quad
 \|X(t)-X_*\|\le1/4,\qquad A_{e,L}(X(t))\le1/2
\end{equation}
whenever the witness exists. Without a witness no such $t$ exists.
This proves the tail bound. Since $k_1=n$, every crossing satisfies
$t\ge T-1/4\ge\pi(L+n^2)-1/4>\max\{3,n\}$.

\emph{Reaching the witness.}
Assume that $k$ exists and write $X_*=(\pi a_0,\ldots,\pi a_{M-1})$.
For $|t-T|\le1/2$ define continuous functions backwards by
\[
 b_M(t)=0,\qquad b_j(t)=\pi a_j+(-1)^{a_j}
        \arcsin\big(b_{j+1}(t)/t^D\big)\quad(j=M-1,\ldots,0).
\]
Each target coordinate has magnitude at most $T$. We use
$|\arcsin q|\le2|q|$ for $|q|\le1$. Inductively,
$|b_{j+1}(t)|\le T+1$ makes the inverse sine argument at most $1/4$
in magnitude and gives $|b_j(t)-\pi a_j|\le1/2$. In particular
$b_0$ maps the interval into itself and has a fixed point $t_0$.
The forward recursion gives $s_j(t_0)=b_j(t_0)$ and $u(t_0)=0$.
Since $|b_{j+1}(t_0)|\le T+1\le4t_0$, the same recursion improves
the coordinate errors to at most $8t_0^{1-D}$. Since $T\ge\pi L$,
we have $t_0\ge L$. Thus \eqref{eq:pair-lip} and \eqref{eq:pair-scales}
give $H_e(t_0)\le1/2$. Since $H_e\ge2$ on both tails, the intermediate
value theorem gives a crossing on each side of $t_0$.

\emph{Counting the crossings.}
Take $v,w$ with $H_e(v),H_e(w)\le2$. By uniqueness of the rounded
point, $d_j=|s_j(v)-s_j(w)|\le1/2$ for $j<M$. On the interval between
these two arguments the cosine has fixed sign and magnitude at least
$1/2$, since both lie within $1/4$ of the same multiple of $\pi$.
Thus
\[
 d_{j+1}\ge \tfrac12 v^D d_j-|v^D-w^D|
          \ge v^D\big(\tfrac12 d_j-\tfrac18 d_0\big).
\]
The last step uses $|v-w|\le1/2$ and \eqref{eq:pair-scales}.
Induction gives $d_{j+1}\ge v^D d_j/8\ge d_j$. In particular
\[
 \|X(v)-X(w)\|\le 8v^{-D}|u(v)-u(w)|.
\]
Since $w\le v+1$, the hypotheses of \eqref{eq:pair-lip} hold with
$X=X(v)$ and $Y=X(w)$. We conclude that
\begin{equation}\label{eq:pair-separation}
 |v-w|\le|u(v)-u(w)|,\qquad
 |A_{e,L}(X(v))-A_{e,L}(X(w))|\le\tfrac14|u(v)-u(w)|.
\end{equation}
At a crossing $|u|\ge1/2$ by \eqref{eq:pair-low}. Two crossings
with the same sign of $u$ have $|u(v)+u(w)|\ge1$. Factoring the
difference of their squares in \eqref{eq:pair-separation} forces
$u(v)=u(w)$ and hence $v=w$. There are exactly two crossings.
Finally, fix a crossing $v$. For $w$ sufficiently close to $v$ we
have $H_e(w)\le2$ and $|u(v)+u(w)|\ge1/2$. The same factorization gives
\[
 |H_e(v)-H_e(w)|\ge\tfrac14|u(v)-u(w)|\ge\tfrac14|v-w|.
\]
Thus $|H_e'(v)|\ge1/4$, so both crossings are simple.
\end{proof}

\section{Discussion}\label{sec:discussion}

The effect of analyticity can be seen by revisiting the two signs
in \cref{lemma:phase}. At an isolated equilibrium a smooth input
determines both signs algorithmically, subject only to zero
recognition for closed terms. The algorithm can succeed without
identifying a single interval on which the signs hold. Analyticity
makes it possible to exhibit such an interval. On the line, this
additional information suffices to compute the boundary of every
bounded region of attraction under \eqref{eq:sc}.

Both the operations and the representation of constants matter.
For example, suppose that coefficients may instead be given by
programs producing rational approximations to any prescribed precision.
Let $c_e=2^{-s}$ if program $e$ first halts at step $s$ on its own
index, and let $c_e=0$ otherwise. Simulation for $p$ steps gives an
approximation of error at most $2^{-p}$. Consider the polynomial
\[
 F_e(x)=-x\,\frac{(1-x^2)^2+c_e}{1+c_e}
                 \left(1-\frac{x^2}{4}\right)^2 .
\]
Every field satisfies $F_e'(0)=-1$ and has the common inner radius
$1/2$. Its basin is $(-1,1)$ if $c_e=0$ and $(-2,2)$ otherwise.
Thus membership of $3/2$ decides halting under this representation.
All coefficients are individually rational. Producing their exact
rational values uniformly would already decide halting. This is why
we specify the finite syntax in \cref{sec:intro}.

\paragraph{A competing equilibrium of even multiplicity.}
Suppose that zero is a hyperbolic sink with bounded region of
attraction. If the exact number $N$ of equilibria is known, one can
find an inner radius under \eqref{eq:sc}. Use \cref{lemma:compact}
to search for $N-1$ pairwise disjoint closed rational intervals away
from zero, each containing a root. The least distance from zero to
these intervals is an inner radius. With at most three equilibria,
boundedness already forces $N=3$.

With at most four equilibria, an extra zero can escape the sign
test in \cref{thm:count}. For rational $0<c<1$, the field
$f(x)=-x(1-x^2)(1-x/c)^2$ has region of attraction $(-1,c)$.
Yet every pair $c<a<1<b$ satisfies $f(a)<0<f(b)$.

\emph{Question 1.} For smooth inputs with a hyperbolic sink at zero,
a bounded region of attraction and at most four equilibria in total,
can one compute an inner radius if the other equilibria need not be
hyperbolic?

\paragraph{How much nesting of sine is necessary?}
The construction in \cref{thm:entire} uses $\sin(x\sin(x^j))$.
For polynomials in $x,\sin x,\cos x$, Chen et al.~\cite[Algorithm~7]{ChenEtAl2023}
give a real root isolation algorithm
covering the whole line. For polynomials in $\sin(x^j),\cos(x^j)$,
Laczkovich~\cite[Theorems~1.1 and~1.2]{Laczkovich2025} decides
root existence under \eqref{eq:sc}. His result allowing $x$ as an
additional generator concerns intervals with rational endpoints.

\emph{Question 2.} Given $Q\in\Q[x,\sin x,\sin(x^2)]$ with $Q(0)=1$,
can one decide GAS of the origin for $\dot x=-xQ(x)^2$? Can one
decide whether $Q$ has only finitely many real zeros?

In the first problem GAS holds exactly when $Q$ has no real zero.
The second also has a local interpretation. Put $B(t)=Q(t)Q(-t)$
and consider the smooth extension by zero of
\[
   \dot x=-x\exp(-1/x^4)B(1/x)^2 .
\]
Since $Q$ is entire and $Q(0)=1$, an infinite set of real zeros
must be unbounded. Thus the origin is locally asymptotically stable
exactly when $Q$ has finitely many real zeros.

\paragraph{The role of Schanuel's conjecture.}
For the ring $\mathcal R=\Z[x,\sin(x^j),\sin(x\sin(x^j)) : j\ge1]$
in \cref{sec:classification}, the local tests use only rational
arithmetic and polynomial ideal membership. The proof of
$\Pi^0_1$-hardness for GAS in \cref{thm:entire} also avoids
\eqref{eq:sc}. Our proof of the matching upper bound uses
\eqref{eq:sc} through the compact zero test in \cref{lemma:compact}.

\emph{Question 3.} Can one prove that GAS is $\Pi^0_1$-complete
for fields in $\mathcal R$ without invoking \eqref{eq:sc}? In
particular, can one avoid \eqref{eq:sc} in deciding whether a
given $F\in\mathcal R$ has a zero on a compact interval with
rational endpoints?

Even a prescribed rational point illustrates the arithmetic issue.
For $P\in\Z[u,v]$, put
\[
  F_P(x)=(x-1)^2+P\bigl(\sin x,\sin(x\sin x)\bigr)^2 .
\]
The only possible real zero of $F_P$ is $1$. Thus $F_P$ has a zero
on $[1/2,3/2]$ exactly when $P(\sin 1,\sin(\sin 1))=0$. By
\cref{lemma:phase}, the same equality holds exactly when GAS fails
for $\dot x=-xF_P(x)$. Thus any proof of the $\Pi^0_1$ upper bound
for GAS yields a decision procedure for this equality. Search in
parallel for a witness to failure of GAS and for a numerical
enclosure of the polynomial value that excludes zero.

\paragraph{Use of AI.}
OpenAI Codex assisted in developing the proofs, reviewing the
literature and drafting the manuscript. Its contributions included
the analysis of singular expressions, the construction of scalar
examples and the decision procedure for the eventual sign. We also
used Codex to develop and check the Lean proofs.

\paragraph{Lean formalization.}
We formalized the main results of \crefrange{sec:phase}{sec:basin}
in Lean~4, incorporating proofs of \eqref{eq:sc} and the polynomial
single-fold representation theorem~\cite{Schanuel2026,SingleFold2026}.
The \href{https://github.com/j49liu/deciding-stability-on-the-real-line/blob/ebde3107725667a48bfe18400d2dfa66edb49d19/THEOREMS.md}{theorem guide}
matches each result to its Lean statement and explains differences
between the proofs. For example, the Lean identity test uses
\eqref{eq:sc} directly, while \cref{lemma:identity} uses only $\ZERO$.
The sources and verification instructions are available at\\
\url{https://github.com/j49liu/deciding-stability-on-the-real-line}
(commit \texttt{ebde310}).

\appendix
\section{An alternative encoding using powers of two}\label{sec:powers}

The lower bounds for smooth inputs in \cref{thm:classification,thm:roa} also follow
from the single-fold representation of Jones and Matijasevi\v{c}
\cite[Theorem~1 and the following paragraph, p.~83]{JonesMatijasevic1982}.
We retain the zero conditions of \cref{thm:encoding}, allow
the exponential function in $Q_e$ and multiply the derivative bound
\eqref{eq:encoding-derivatives} by $\exp(2t^2)$.

Apply their theorem to the set of codes $(e+n)^2+e$ for $(e,n)\in U$.
The code determines $e+n$ by taking the integer part of its square
root, and hence determines the pair. Each accepted code has a unique
tuple of natural witnesses for an equality built from addition,
multiplication and $a\mapsto2^a$. Other codes have no witnesses.
Introduce variables for the code, $n$ and each intermediate value.
Impose the defining equations and
express each natural unknown as a sum of four integer squares. This
gives polynomial equations as in \eqref{eq:encoding-witness} together
with $k_j=2^{k_i}$ for finitely many pairs $(i,j)\in G$. The polynomial
equations enforce $k_i,k_j\ge0$ for each pair. There are only finitely
many witnesses for each $e,n$.

Add a coordinate $\rho$ to $X=(z,y)$ and set $\rho_*=(\log 2)/\pi$.
To control the errors in the power equations, increase the weight to
$B_e(X)=1000(1+M_e(X))(1+\|X\|_2^2)^2$.
In \eqref{eq:encoding-penalty} add $\rho^2$ to the unweighted part
of $H_e$. Add
\[
  \bigl(\exp(z\rho)-2\bigr)^2+
  \sum_{(i,j)\in G}\bigl(z\exp(y_i\rho)-y_j\bigr)^2
\]
to the sum multiplied by $B_e(X)^2$, using the enlarged $X$ throughout.
At a witness $X_*=(\pi,\pi k,\rho_*)$ we have
$H_e(X_*)=(\pi-3)^2+\rho_*^2<1/4$.

Suppose $H_e(X)\le1$ and write $B=B_e(X)$. The same rounding gives
$|z-\pi|,\|y-\pi k\|_\infty\le2/B$ and all polynomial equations.
Since $|\exp(z\rho)-2|\le1/B$, the mean value theorem for $\log$
gives $|z\rho-\log 2|\le1/B$. Hence $|\rho-\rho_*|\le2/B$ as $z\ge2$.
For $(i,j)\in G$, put $u=y_i$, $v=y_j$. Then
\[
 |k_i\log 2-u\rho|\le 2(1+|u|)/B<1,\qquad
 \exp(u\rho)\le (1+|v|)/2 .
\]
Using $|\exp(a)-1|\le3|a|$ for $|a|\le1$ gives
\begin{align*}
 \pi|2^{k_i}-k_j|
 &\le \pi\exp(u\rho)|\exp(k_i\log 2-u\rho)-1|
       +|z-\pi|\exp(u\rho)+3/B\\
 &\le \bigl(3\pi(1+|u|)(1+|v|)+|v|+4\bigr)/B<1.
\end{align*}
Integrality forces equality in every power equation. Thus the sublevel
set is empty for $U_e$ empty and bounded for $U_e$ finite.

For $A=1+e^2+\|X_*\|_2^2$ and $\|X-X_*\|_\infty\le1/A$, the arguments
$z\rho,y_i\rho$ change by at most $(\|X_*\|_\infty+|\rho_*|+1)/A\le3$.
At $X_*$ their exponentials
equal $2,k_j$, respectively, with $k_j\le\|X_*\|_\infty/\pi$.
Thus the gradient bound \eqref{eq:encoding-gradient} still holds on
this box, and the proof using \eqref{eq:encoding-Q} applies unchanged.
After substitution of $h(t)$ each exponential argument has magnitude
at most $t^2$ and derivatives of polynomial growth. Each expanded term
contains at most two exponential factors. This gives the stated
derivative bound. In \eqref{eq:flat-family} and \eqref{eq:basin-family} the resulting
factor $\exp(-1/x^4+4/x^2)$ still decays faster than every power of $|x|$.

For \cref{thm:entire} only emptiness and the existence of a large
zero matter. Apply the Davis--Putnam--Robinson--Matiyasevich theorem
\cite[Theorem~8.1]{Poonen2014} to the halting set and adjoin the
equation $n=1$. The polynomial construction in \cref{sec:encoding}
then gives $Q_e(t)>t^2$ for nonhalting inputs and a root $r\ge\pi$
for halting inputs, regardless of the number of witnesses. This
retains the entire family with sine as its only transcendental operation.

\bibliographystyle{abbrv}
\bibliography{refs}
\end{document}